\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={Grauert-Riemenschneider vanishing for parabolic Springer resolutions in positive characteristic}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\uu}{\mathfrak{u}}
\newcommand{\Lb}{\mathcal{L}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Up}{U^{+}}
\newcommand{\UPp}{U_P^{+}}
\newcommand{\pr}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\lean}[1]{\texttt{#1}}

\begin{document}

\title[Vanishing for parabolic Springer resolutions]{Grauert--Riemenschneider vanishing for parabolic Springer resolutions in positive characteristic}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
Let $k$ be an algebraically closed field of characteristic $p>0$ and $G$ a connected simply connected semisimple algebraic group over $k$. Let $T\subset B\subset P\subset G$ be a maximal torus, a Borel subgroup, whose roots are taken negative, and any parabolic subgroup. Let $U_P$ be the unipotent radical of $P$, $\mathfrak{u}_P$ its Lie algebra, and $\lambda$ any dominant character of $P$. We prove that $H^i(G\times^P U_P,\mathcal{L}(\lambda))=0$ for all $i>0$, where $P$ acts on $U_P$ by conjugation. If $p$ is good for $G$, then also $H^i(G/P,S(\mathfrak{u}_P^*)\otimes k_\lambda)=0$ and $H^i(T^*(G/P),\mathcal{L}(\lambda))=0$ for all $i>0$. The last statement was conjectured by Brion and Kumar. The proof embeds $G\times^P U_P$ as the special fiber of a one-parameter family whose other fibers are, informally, affine. The Frobenius splitting function of Kumar, Lauritzen and Thomsen lifts to this family and yields a twisted Frobenius map on cohomology that is split modulo the parameter $t$. In each positive degree one power of $t$ kills the cohomology of all tensor powers of $\mathcal{L}(\lambda)$, so iterating the twisted Frobenius map, in the manner of Mehta and van der Kallen, kills the higher cohomology of the family and hence of the special fiber. The argument needs neither birationality of the moment map nor a splitting that vanishes on its exceptional locus. All results have been formalized in Lean, with cohomology computed by \v{C}ech complexes of finite affine covers.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $G$ be a semisimple algebraic group and $P$ a parabolic subgroup. The partial flag variety $G/P$ is projective, and its cotangent bundle $T^*(G/P)$ is a homogeneous vector bundle over it. In good characteristic $T^*(G/P)$ is isomorphic to $G\times^P\uu_P$, where $\uu_P$ is the Lie algebra of the unipotent radical $U_P$ of $P$, and the map $[g,X]\mapsto\Ad(g)X$ sends it onto the closure of a nilpotent orbit in the Lie algebra $\g$ of $G$. For a Borel subgroup $P=B$ this is Springer's resolution of the nilpotent cone; in general it is called a parabolic Springer resolution. A character $\lambda$ of $P$ defines a line bundle $\Lb(\lambda)$ on $G/P$, and we use the same name for its pullback to $T^*(G/P)$. The question of this paper is whether the higher cohomology groups $H^i(T^*(G/P),\Lb(\lambda))$, $i>0$, vanish whenever $\lambda$ is dominant.

In characteristic zero the answer is yes. Borho and Kraft deduced the vanishing for the structure sheaf of $G\times^P\uu_P$ from the Grauert--Riemenschneider theorem~\cite[Appendix~A2, p.~102]{BoK}, and Broer proved it for every dominant line bundle on $T^*(G/P)$ over $\C$~\cite[p.~2]{Br94}. The precise statement is~\cite[Theorem~2.2]{Br94}, which we know through~\cite[Introduction]{Ta}; see also~\cite[\S5.C, p.~182]{BK}. We know the Grauert--Riemenschneider theorem~\cite[Satz~2.3]{GR} through~\cite[Appendix~A2]{BoK} and~\cite[proof of Theorem~5.3.2]{BK}. It fails in positive characteristic by a counterexample of Raynaud~\cite{Ray}, which we cite through~\cite[\S1]{MvdK1}.

In positive characteristic, Brion and Kumar recorded the vanishing for ample $\Lb(\lambda)$ and wrote: ``It is natural to conjecture that this vanishing remains true for any dominant $\lambda\in X^*(P)$''~\cite[p.~154]{BK}. They returned to it in their comments: ``We believe that Theorem~5.2.11 should remain true for any dominant $\lambda\in X^*(P)$''~\cite[\S5.C, p.~182]{BK}. Bezrukavnikov, Mirkovi\'c and Rumynin wrote of the case $\lambda=0$ that ``It is expected to hold in characteristic $p$''~\cite[Remark~1.10.2]{BMR}, and Samokhin recorded the same belief~\cite[Remark~2.1]{Sam}. Bezrukavnikov and Mirkovi\'c wrote that it ``has not been established in general (to our knowledge) in positive characteristic $p$ except for indefinitely large $p$''~\cite[Remark~4.2.1(c)]{BM}. Bendel, Nakano, Parshall and Pillen described such results as ``known over $\C$, and as yet unproved in positive characteristic''~\cite[p.~viii]{BNPP}. In 2024 Tange called it ``an open problem''~\cite[Introduction, p.~1]{Ta}.

The vanishing matters in representation theory. When $p$ exceeds the Coxeter number $h$, the cohomology algebra of the first Frobenius kernel $G_1$ is the coordinate algebra of the nilpotent cone. According to~\cite[\S7.1]{BNPP}, this was first proved by Friedlander and Parshall~\cite{FP} for $p\ge 3(h-1)$, and Andersen and Jantzen~\cite{AJ} improved the bound to $p>h$ by different methods. The key ingredient of the latter proof is the vanishing for $P=B$~\cite[proof of Theorem~8]{KLT}. Andersen and Jantzen also computed some cases with $p\le h$~\cite[\S6]{AJ}. For very good primes $p\ge 3$ in general, Bendel, Nakano, Parshall and Pillen identified this algebra with the functions on a suitable $G\times^P\uu_P$ under the assumption that the vanishing holds~\cite[Theorem~7.3.1(a)]{BNPP}; see also~\cite[Theorem~7.3.2]{BNPP} for $\SL_{n+1}$ when $p$ divides $n+1$. Lin and Nakano made a similar assumption, combined with the existence of a good filtration~\cite[\S7.1]{LN}. Bezrukavnikov, Mirkovi\'c and Rumynin deduced derived affinity of sheaves of differential operators on partial flag varieties from the vanishing of the higher cohomology of these sheaves, which follows from the vanishing for the structure sheaf of $T^*(G/P)$~\cite[\S1.10 and Remark~1.10.2]{BMR}. The vanishing has also served in the study of singularities of nilpotent orbit closures~\cite[\S5]{KLT}, \cite[\S5.3]{BK}, and, as Tange notes~\cite[Introduction]{Ta}, it turns a formula for an Euler characteristic into a formula for the character of the space of global sections. We mention these uses only as background. This paper proves the vanishing and none of its consequences.

\subsection{Main result}
We follow the conventions of Kumar, Lauritzen and Thomsen~\cite[\S1.1]{KLT}. Let $k$ be an algebraically closed field of characteristic $p>0$ and $G$ a connected simply connected semisimple algebraic group over $k$. Fix a maximal torus $T$, a Borel subgroup $B\supset T$ and a parabolic subgroup $P\supset B$. The roots of $T$ in the Lie algebra of $B$ are the negative roots. Let $L$ be the Levi subgroup of $P$ containing $T$, $U_P$ the unipotent radical of $P$, and $\g$, $\pp$, $\uu_P$ the Lie algebras. A weight $\lambda$ of $T$ is a \emph{dominant character of $P$} if $\pr{\lambda}{\alpha^\vee}=0$ for every root $\alpha$ of $L$ and $\pr{\lambda}{\alpha^\vee}\ge 0$ for every positive root $\alpha$.

For an affine variety $W$ with an action of $P$ we write $G\times^P W$ for the associated bundle over $G/P$, and $\Lb(\lambda)$ for the line bundle on $G/P$ associated with the one-dimensional $P$-module $k_\lambda$, as well as for its pullback to $G\times^P W$. The cohomology $H^i(G\times^P W,\Lb(\lambda))$ is by definition the cohomology on $G/P$ of the bundle associated with the $P$-module $k[W]\otimes k_\lambda$, written $H^i(G/P,k[W]\otimes k_\lambda)$. The prime $p$ is \emph{good} for $G$ if it divides no coefficient of a highest root written in terms of simple roots~\cite[Definition~5.1.8]{BK}.

\begin{theorem}\label{thm:main}
Let $k$, $G$, $T$, $B$ and $P$ be as above, and let $\lambda$ be a dominant character of $P$. Then $\lambda$ extends to a character of $P$, and for every such extension the following hold for all $i>0$.
\begin{enumerate}
\item[(a)] $H^i(G\times^P U_P,\Lb(\lambda))=0$, where $P$ acts on $U_P$ by conjugation.
\item[(b)] If $p$ is good for $G$, then $H^i(G/P,S(\uu_P^*)\otimes k_\lambda)=0$, where $P$ acts on $\uu_P$ by the adjoint action, and $H^i(T^*(G/P),\Lb(\lambda))=0$, where $T^*(G/P)=G\times^P(\g/\pp)^*$ with the coadjoint action.
\end{enumerate}
\end{theorem}

The theorem includes the cases $P=B$, $P=G$ and $\lambda=0$. Part~(a) has no hypothesis on $p$.

\begin{remark}[Relation to the statements in the literature]\label{rem:relation}
The second vanishing in~(b) is the conjecture of Brion and Kumar~\cite[p.~154 and \S5.C]{BK}, whose Theorem~5.2.11 assumes that $p$ is good and whose setting is that of connected simply connected semisimple groups~\cite[p.~154]{BK}, as is that of~\cite[\S1.1]{KLT}.

The first vanishing in~(b) is statement~$(*)$ of Tange~\cite[Introduction]{Ta}, for connected simply connected semisimple groups and good $p$. Tange poses the question for any reductive group and names no condition on $p$ there. His own results assume that $p$ is good~\cite[Proposition~1 and Theorem~2]{Ta}, as does~\cite[Theorem~5]{KLT}, and the proof of~\cite[Theorem~2]{Ta} reduces to the simply connected semisimple case. The same vanishing gives assumptions~(A1) and~(A1)$'$ of~\cite[\S7.2, p.~66]{BNPP} for good $p$. Those assumptions name no condition on $p$ and are written with derived induction $R^i\ind_P^G$, which agrees with cohomology on $G/P$~\cite[\S1.1]{Ta}.

Tange~\cite[\S1.1]{Ta} takes the roots of $B$ positive and defines $\Lb(\lambda)$ through $k_{-\lambda}$, which describes the same line bundle. Brion and Kumar~\cite[\S5.1]{BK} also take the roots of $B$ positive and name line bundles in the same way as we do. Our convention agrees with~\cite[\S1.1]{KLT} and~\cite[\S1.2]{BNPP}. These sources impose the conditions on $\lambda$ for simple roots only~\cite[\S1.1]{KLT}, \cite[\S1.1]{Ta}. We impose them for all roots, which is equivalent.

Part~(a) concerns the variety that Kumar, Lauritzen and Thomsen split without a condition on $p$~\cite[Theorem~4]{KLT}.

In the formal statement, groups are closed subgroups of $\GL_n(k)$ and cohomology is alternating \v{C}ech cohomology for finite covers of $G/P$ by affine open subsets over which $G\to G/P$ is trivial (Section~\ref{sec:prelim}). This is the cohomology of a covering in Serre's work~\cite[nos.~18 and~20]{FAC}, which for affine coverings computes the cohomology of the variety~\cite[no.~47, Theorem~4]{FAC}. Its agreement with sheaf cohomology is standard~\cite[III, Theorem~4.5]{Har}. The identification of the cohomology of $\Lb(\lambda)$ on $G\times^P W$ with that of $k[W]\otimes k_\lambda$ on $G/P$ is~\cite[Lemma~5.2.2]{BK} and~\cite[\S1.1]{Ta}, and the description of $T^*(G/P)$ as $G\times^P(\g/\pp)^*$ is taken from~\cite[\S2, p.~611]{KLT}.
\end{remark}

\subsection{What was known}
The following cases were known in positive characteristic, mostly in good characteristic.
\begin{itemize}
\item For $P=B$, Andersen and Jantzen proved the vanishing for $p>h$ when $\lambda=0$ or $\lambda$ is strongly dominant~\cite[Theorem~3.6]{AJ}, and for $p\ge h-1$ and dominant $\lambda$ when all components are classical or of type $G_2$~\cite[Proposition~5.4]{AJ}. We cite these two statements through~\cite[\S3]{KLT} and~\cite[\S5.C]{BK}.
\item Kumar, Lauritzen and Thomsen proved the vanishing for $P=B$~\cite[Theorem~2]{KLT}, for any $P$ when $\lambda$ is $P$-regular, that is, when $\Lb(\lambda)$ is ample~\cite[Theorem~5]{KLT}, and for $\lambda=0$ when the Levi subgroup has one short simple root~\cite[Theorem~6]{KLT}; see also~\cite[Theorems~5.2.1 and~5.2.11]{BK}.
\item Thomsen proved it for $\lambda=0$ when the Levi subgroup is spanned by pairwise orthogonal short simple roots~\cite[proof of Theorem~2]{Th}.
\item According to~\cite[\S7.4]{BNPP}, Christophersen verified it for $\lambda=0$ in type $E_6$ for $p\ge 5$, for the Levi subgroups listed in~\cite[Appendix~A.1]{BNPP}; see~\cite[Example~3.15 and \S4.4]{Ch}. The same section~\cite[\S7.4]{BNPP} reports a computer verification in type $E_7$ for $p\ge 7$, again for the Levi subgroups listed there.
\item Samokhin proved it for $\lambda=0$ on the cotangent bundle of a smooth quadric in odd characteristic~\cite[Lemma~2.1]{Sam}.
\item Mehta and van der Kallen treated $\lambda=0$ for one class of parabolic subgroups of $\GL_n$, through a splitting of $G\times^B\mathfrak{b}$~\cite[\S4.9]{MvdK2}. In the version of~\cite{Ta} on the author's homepage, the third of Remarks~2.2 calls part of this proof incomplete.
\item Tange proved the vanishing in all of type $A$ and, in any type, whenever each irreducible component of the stabilizer of $\lambda$ that is not contained in the Levi subgroup has type $A$~\cite[Theorem~2]{Ta}.
\item Kato proved it in type $A$, also for smaller root ideals~\cite[Corollary~5.4 and Remark~5.5(2)]{Ka}.
\end{itemize}

Two further results come close. L\H{o}rincz proved a vanishing theorem for homogeneous bundles on whose fiber the unipotent radical acts trivially, under a good filtration hypothesis~\cite[Theorem~3.10(1)]{Lo}. Bender and Perrin gave a Frobenius splitting relative to an ample divisor for bundles that coincide with $G\times^P\uu_P$ for six cominuscule parabolic subgroups, without deducing vanishing~\cite[Proposition~5.1.1 and Table~1]{BP}.

For ample $\Lb(\lambda)$, the vanishing follows from the existence of a Frobenius splitting~\cite[Theorem~5]{KLT}. Earlier proofs for $\lambda=0$ by Frobenius splitting use the theorem of Mehta and van der Kallen~\cite[Theorem~1.2]{MvdK1}. Since the canonical bundle of $G\times^P\uu_P$ is trivial, that theorem applies once the map to the orbit closure is birational and one has a splitting given by the $(p-1)$-st power of a function that vanishes on the exceptional locus~\cite[Introduction]{Ta}. Tange found such a splitting in type $A$ by computing degrees of minors~\cite[Introduction]{Ta}. Of extending the method of~\cite{MvdK2}, Hague wrote: ``A main hope of algebraic Frobenius splitting is to extend this result to other types''~\cite[Remark~3.5(2)]{Ha}.

\subsection{What is new}
To our knowledge, no proof of the vanishing for all parabolic subgroups and all dominant characters in positive characteristic was public before this one. In particular, the following appear to be new.
\begin{enumerate}
\item The general case in types $B$, $C$, $D$, $E$ and $F_4$, including $\lambda=0$ for most parabolic subgroups and nonzero non-ample dominant $\lambda$ outside the range of~\cite[Theorem~2]{Ta}.
\item The vanishing on $G\times^P U_P$ in bad characteristic.
\item A single vanishing argument that depends neither on the type of $G$ nor on birationality of the moment map.
\item The method: a one-parameter deformation of $G\times^P U_P$ whose other fibers are acyclic, a twisted Frobenius map on it that is split only modulo the parameter $t$, and one annihilator of cohomology for all tensor powers.
\end{enumerate}

The ingredients are known, and each is proved again in Lean in the form needed here.
\begin{itemize}
\item The Frobenius splitting function on $G\times^P U_P$ is that of Kumar, Lauritzen and Thomsen~\cite[Theorem~4]{KLT}. We recompute its trace in coordinates.
\item The canonical bundle of $G\times^P U_P$ is trivial~\cite[Lemma~4]{KLT}. Here this takes the form that transition maps between charts have Jacobian determinant $1$, shown by a computation at the origin of the same kind.
\item Informally, the family we use is a slice of the multiplicative partial Grothendieck--Springer resolution $G\times^P P\to G$. Kumar, Lauritzen and Thomsen observed that the same functions split $G\times^B B$~\cite[Remark~1]{KLT}; see~\cite[Exercise~5.1.E.7]{BK}, and~\cite[Exercise~5.1.E.5]{BK} for the triviality of the canonical bundle of $G\times^P P$. They wrote: ``Since we have no nontrivial applications of these results we do not give any proofs''~\cite[Remark~1]{KLT}.
\item Mehta and van der Kallen kill higher cohomology supported on a compatibly split divisor by iterating Frobenius~\cite[Theorem~1.1]{MvdK1}, and note that variations are possible~\cite[Remark~1.3]{MvdK1}. We adapt this mechanism to a twisted Frobenius map that is split only modulo $t$.
\item The Springer isomorphism in good characteristic is due to Springer for Borel subgroups~\cite[Proposition~3.5]{Sp}. It is stated for parabolic subgroups in~\cite[Proposition~3]{KLT} and proved in~\cite[Proposition~5.1.9]{BK}. The identification of $\uu_P$ with $(\g/\pp)^*$ is recorded in~\cite[\S2]{KLT}, citing~\cite[Lemma~4.4]{Sp}, and in~\cite[Corollary~5.1.11]{BK}. Our construction uses the trace form of a representation, as does that of Bardsley and Richardson~\cite[Corollary~9.3.4]{BR}, which we know through the description of Premet~\cite[\S3.5]{Pr}.
\item \v{C}ech cohomology for affine covers and the finiteness theorem go back to Serre~\cite[nos.~20 and~22; no.~47, Theorem~4; no.~63, Proposition~3(b); no.~66, Theorem~1]{FAC}.
\item The structure theory of reductive groups is classical. It includes Chevalley's theorem on the radical, which we prove by an argument after Luna~\cite[pp.~1--5]{Lu}.
\end{itemize}

\subsection{Limits}
The forms on $\uu_P$ and on $T^*(G/P)$ need good characteristic. In bad characteristic only $G\times^P U_P$ is covered. Only connected simply connected semisimple groups are treated. We prove nothing about normality of Richardson orbit closures or about birationality or the degree of the moment map, so the identification of the cohomology of $G_1$ with functions on an orbit closure in~\cite[Theorem~7.3.1(b)]{BNPP} keeps its normality hypothesis. The argument uses the whole of $U_P$. There is no result for smaller $P$-stable ideals of $\uu_P$, for vector bundles of higher rank such as those studied in type $A$ over $\C$ in~\cite[Theorem~2.2]{Gran}, for restrictions over Schubert varieties or for Dolbeault cohomology. No Frobenius splitting that vanishes on the exceptional locus of the moment map is constructed. The existence of good filtrations on the spaces of global sections~\cite[Remark~3]{KLT}, \cite[Corollary~5.1.13]{BK} is not treated here.

The Lean proof~\cite{Repo} has about 54{,}000 lines and assumes no result from the literature. This paper gives every idea and the nonstandard arguments. Routine verifications are summarized, with pointers to the files of the development that contain them. These pointers are relative to the folder \lean{SpringerVanishing}.

\subsection{Outline of the proof}
\emph{The deformation.} Choose a cocharacter $c$ of the center of $L$ that contracts $U_P$. Over an open subset $V\subset\Gm$ containing $1$, let $P$ act on $V\times U_P$ by $q\cdot(s,v)=(s,c(s)^{-1}q\,c(s)\,v\,q^{-1})$. The family $Z=G\times^P(V\times U_P)$ maps to $G$ by $\mu[g,(s,v)]=g\,c(s)\,v\,g^{-1}$. Its fiber at $s=1$ is $G\times^P U_P$. For $s\ne 1$ in $V$, every point of the fiber can be written $[g',(s,1)]$, and informally the fiber is the affine variety $G/L$ (Section~\ref{sec:deform}). Put $t=s-1$.

\emph{The twisted Frobenius splitting.} The splitting function of~\cite[Theorem~4]{KLT} is the pullback of a function $\varphi$ on $G$, so $\varphi\circ\mu$ extends it to $Z$. We compute the Cartier trace of this function on $G\times^P U_P$ along a reduced word and show that it is a nonzero constant. On $Z$ the trace against $\varphi\circ\mu$ defines an operator $\psi$ from sections of $\Lb(\lambda)^{\otimes pm}$ to sections of $\Lb(\lambda)^{\otimes m}$ with $\psi(t^{p-1})=1+tb$ for a global function $b$ (Section~\ref{sec:split}).

\emph{Vanishing.} Cover $G/P$ by translates of the big cell. Away from $t=0$ there is an explicit partition of unity subordinate to this cover, so each higher cocycle on $Z$ is killed by a power of $t$. The sections of all powers $\Lb(\lambda)^{\otimes m}$ together form one finitely generated graded module, and Serre's finiteness theorem gives, in each cohomological degree, one power of $t$ that works for all $m$. The map $x\mapsto t^{p-1}x^p$ is split by $\psi$ up to the factor $1+tb$, which acts invertibly on $t$-torsion. A high iterate of this map is divisible by the annihilating power of $t$. Hence the higher cohomology of $Z$ vanishes, and by the long exact sequence so does that of $G\times^P U_P$ (Section~\ref{sec:vanish}).

\emph{Good characteristic.} For each irreducible component of the root system we choose a small representation whose trace pairing is nonzero on opposite root spaces. Pairing with this representation gives a $P$-equivariant isomorphism of $U_P$ with $(\g/\pp)^*$, and composing with the inverse of its differential gives one with $\uu_P$ (Section~\ref{sec:good}).

Sections~\ref{sec:prelim} and~\ref{sec:ext} collect the definitions, the structure theory and the extremal functions used throughout.

\section{Definitions and structure theory}\label{sec:prelim}

\subsection{Groups, roots and weights}
Throughout, $k$ is an algebraically closed field of characteristic $p>0$. As in the classical theory of linear algebraic groups, an algebraic group is a Zariski closed subgroup of some $\GL_n(k)$. A group $G$ is \emph{semisimple} if it is connected and has no nontrivial closed connected normal solvable subgroup. A \emph{Borel subgroup} $B$ is a maximal closed connected solvable subgroup, and a \emph{parabolic subgroup} $P$ is a closed subgroup containing $B$. The \emph{unipotent radical} $U_P$ is the subgroup generated by the closed connected normal unipotent subgroups of $P$. The Lie algebra of a closed subgroup is its Zariski tangent space at $1$, on which the group acts by conjugation of matrices.

The maximal torus $T$ is given by an isomorphism $(k^\times)^r\cong T$, so that weights and coweights are elements of $\Z^r$, paired by $\pr{\mu}{c}=\sum_i\mu_ic_i$. We write weights additively and write $\mu(t)\in k^\times$ for the value of $\mu$ at $t\in T$. The roots $\Phi$ are the nonzero weights of $T$ on $\g$, and the positive roots $\Phi^+$ are those outside the Lie algebra of $B$. The coroot $\alpha^\vee$ is the coweight with $\pr{\alpha}{\alpha^\vee}=2$ such that some element of the normalizer of $T$ acts on weights by the reflection $s_\alpha(\mu)=\mu-\pr{\mu}{\alpha^\vee}\alpha$. The group $G$ is \emph{simply connected} if the coroots span the cocharacter lattice. A weight $\mu$ is \emph{dominant} if $\pr{\mu}{\alpha^\vee}\ge 0$ for all $\alpha\in\Phi^+$. The roots of $L$ are the roots $\alpha$ such that $\alpha$ and $-\alpha$ both occur in $\pp$.

A simple root is a positive root that is not a sum of two positive roots, and a highest root is a positive root maximal for the order in which $\beta\ge\theta$ means that $\beta-\theta$ is a sum of positive roots. Each irreducible component has one highest root. The prime $p$ is good if it divides no nonzero coefficient of a highest root in the basis of simple roots.

\subsection{Homogeneous bundles and cohomology}
A \emph{$P$-variety} $W$ is an affine variety with an algebra $k[W]$ of regular functions and an action of $P$. The three fibers in Theorem~\ref{thm:main} are $U_P$ with conjugation, $\uu_P$ with the adjoint action, whose functions are $S(\uu_P^*)$, and $(\g/\pp)^*$ with the coadjoint action $(q\cdot\xi)(\Ad(q)X)=\xi(X)$.

\begin{definition}\label{def:chart}
For a regular function $f$ on $G$ let $D(f)=\{g\in G:f(g)\ne 0\}$. We call $D(f)/P$ a \emph{chart} of $G/P$ if $f$ is semi-invariant under right translation by $P$ and there is a regular map $\pi\colon D(f)\to P$ with $\pi(gq)=\pi(g)q$ for $q\in P$. A \emph{cover} is a finite family of charts whose union is $G/P$.
\end{definition}

Over a chart, $G\to G/P$ is a trivial $P$-torsor and $D(f)/P$ is the affine variety $\pi^{-1}(1)$. The intersection of finitely many charts is cut out by the product of their functions $f$.

\begin{definition}\label{def:section}
Let $\chi$ be a character of $P$. A \emph{section} of $\Lb(\chi)$ on $G\times^P W$ over $D(f)/P$ is a regular function $F$ on $D(f)\times W$ such that
\[
F(gq,w)=\chi(q)^{-1}F(g,q\cdot w)\qquad(g\in D(f),\ q\in P,\ w\in W).
\]
\end{definition}

This is the rule $F(gq)=q^{-1}\cdot F(g)$ of~\cite[\S1.7]{KLT} for the $P$-module $k[W]\otimes k_\chi$. Regularity on $D(f)\times W$ means that $f^dF$ extends to an element of $k[G]\otimes k[W]$ for some $d$.

\begin{definition}\label{def:cech}
For a cover $(D(f_j)/P)_{j}$ we use the alternating \v{C}ech complex: a cochain of degree $i$ assigns a section to each set of $i+1$ indices, and $(dc)_S=\sum_{j\in S}\pm c_{S\setminus\{j\}}$ with the usual signs. We say that $H^i(G\times^P W,\Lb(\chi))=0$ for all $i>0$ if a cover exists and, for every cover and every $i>0$, every cocycle of degree $i$ is a coboundary.
\end{definition}

\subsection{Structure theory}
The rest of the proof uses the following standard facts about $G$. Write $U$ and $\Up$ for the subgroups generated by the negative and by the positive root groups below. Thus $U$ is the unipotent radical of $B$ and $\Up$ its opposite.

\begin{proposition}\label{prop:struct}
\begin{enumerate}
\item[(a)] The roots and coroots form a reduced root datum. The simple coroots form a basis of the cocharacter lattice, the simple roots are linearly independent, and every positive root is a nonnegative combination of them.
\item[(b)] For each $\alpha\in\Phi$ there is a root group $x_\alpha\colon k\to G$ with $t\,x_\alpha(a)\,t^{-1}=x_\alpha(\alpha(t)a)$ for $t\in T$, whose velocity $e_\alpha$ at $0$ spans the root space $\g_\alpha$. Moreover $\g=\operatorname{Lie}(T)\oplus\bigoplus_{\alpha\in\Phi}ke_\alpha$.
\item[(c)] Put $h_\alpha(s)=\alpha^\vee(s)$ and $n_\alpha=x_\alpha(1)x_{-\alpha}(-1)x_\alpha(1)$. Then $n_\alpha$ acts on weights by $s_\alpha$, and
\begin{equation}\label{eq:weyl}
x_\alpha(s)\,x_{-\alpha}(-1/s)\,x_\alpha(s)=h_\alpha(s)\,n_\alpha \qquad(s\ne 0),
\end{equation}
\begin{equation}\label{eq:exch}
x_{-\alpha}(b)\,x_\alpha(a)=x_\alpha(a/z)\,h_\alpha(1/z)\,x_{-\alpha}(b/z) \quad(z=1+ab\ne 0).
\end{equation}
\item[(d)] Elements of the normalizer of $T$ permute the root groups. For $\alpha\notin\{\beta,-\beta\}$ the commutator of $x_\alpha(a)$ and $x_\beta(b)$ lies in the group generated by the root groups of the roots $i\alpha+j\beta$ with $i,j>0$. If $\Psi\subset\Phi$ lies in an open half space and contains every root of the form $i\alpha+j\beta$, $i,j>0$, with $\alpha,\beta\in\Psi$, then the product of the root groups of $\Psi$ in any order is an isomorphism of affine space onto the group they generate.
\item[(e)] $G$ is generated by $T$ and the root groups, $B=TU$ where $U$ is generated by the negative root groups, and $G$ is covered by the sets $w\Up B$ with $w$ in the normalizer of $T$.
\item[(f)] There is a cocharacter $c$ with $\pr{\alpha}{c}\le 0$ for $\alpha\in\Phi^+$ such that $U_P$ is generated by the root groups with $\pr{\beta}{c}>0$, and $P=L\ltimes U_P$ where $L$ is generated by $T$ and the root groups with $\pr{\beta}{c}=0$. The two projections of this decomposition are regular, and $\pp$ and $\uu_P$ are spanned by the corresponding root vectors together, for $\pp$, with $\operatorname{Lie}(T)$.
\end{enumerate}
\end{proposition}

We write $\Phi(U_P)$ for the roots with $\pr{\beta}{c}>0$, $\Phi(\UPp)=-\Phi(U_P)\subset\Phi^+$, and $\UPp$ for the group generated by the corresponding root groups. Relations~\eqref{eq:weyl} and~\eqref{eq:exch} are those of $\SL_2$ with $x_\alpha$ upper triangular, $x_{-\alpha}$ lower triangular and $h_\alpha(s)=\operatorname{diag}(s,s^{-1})$. Solving~\eqref{eq:weyl} for the middle factor gives, for $a\ne 0$,
\begin{equation}\label{eq:bruhat1}
x_{-\alpha}(a)=x_\alpha(1/a)\,h_\alpha(-1/a)\,n_\alpha\,x_\alpha(1/a).
\end{equation}
Since $n_\alpha^2=h_\alpha(-1)$ and $n_\alpha$ conjugates $x_\alpha$ into $x_{-\alpha}$, this yields
\begin{equation}\label{eq:bruhat2}
x_{-\alpha}(b)\,n_\alpha=x_\alpha(1/b)\,h_\alpha(1/b)\,x_{-\alpha}(e)\qquad(b\ne 0)
\end{equation}
for some $e\in k$ (\lean{TraceLib/\allowbreak{}SplitBasic\allowbreak{}.lean}, \lean{ExtLib/\allowbreak{}Roots\allowbreak{}.lean}).

Proposition~\ref{prop:struct} is classical. We indicate how the Lean development obtains it and leave the details to the files cited.

\emph{Foundations.} The coordinate ring of a closed subgroup of $\GL_n(k)$ is a quotient of the coordinate Hopf algebra of $\GL_n$ in the Tau Ceti library (\lean{HopfLib/\allowbreak{}Coord\allowbreak{}.lean}). Through this bridge one obtains smoothness, tangent spaces, weight spaces and the existence and conjugacy of Borel subgroups (\lean{HopfLib/\allowbreak{}Smooth\allowbreak{}.lean}, \lean{HopfLib/\allowbreak{}Lie\allowbreak{}.lean}, \lean{HopfLib/\allowbreak{}Conj\allowbreak{}.lean}). For a cocharacter $d$ of a torus in a closed connected group $H$, the dynamic subgroups $P(d)$, $U(d)$, $Z(d)$ consist of the elements $g$ for which $d(s)gd(s)^{-1}$ has a limit as $s\to 0$, has limit $1$, or is constant (\lean{HopfLib/\allowbreak{}Dyn\allowbreak{}.lean}). A connected solvable group is the semidirect product of its unipotent radical and a maximal torus (\lean{HopfLib/\allowbreak{}Solv\allowbreak{}.lean}). In a weight basis, multiplication $U(-d)\times P(d)\to H$ is an isomorphism onto the open set where certain minors do not vanish, and $Z(d)$ is connected (\lean{RootCalc/\allowbreak{}Cell\allowbreak{}.lean}).

\emph{Projective geometry.} Projective varieties are handled as cones in rational representations. By Chevalley's theorem on images, orbits are open in their closures and every closed invariant cone contains a closed orbit (\lean{TraceLib/\allowbreak{}OrbOpen\allowbreak{}.lean}). The Lie--Kolchin theorem, Borel's fixed point theorem and the Kostant--Rosenlicht theorem are proved in this language, using that in characteristic $p$ the unipotent elements are those of $p$-power order (\lean{TraceLib/\allowbreak{}Kolchin\allowbreak{}.lean}, \lean{TraceLib/\allowbreak{}Orb\allowbreak{}.lean}). Every closed subgroup is the stabilizer of a line (\lean{DatumLib/\allowbreak{}Chev\allowbreak{}.lean}). A closed orbit in the variety of complete flags of $k^n$ models $H/B$ (\lean{DatumLib/\allowbreak{}Model\allowbreak{}.lean}). Orbits of minimal dimension are closed (\lean{HopfLib/\allowbreak{}Dim\allowbreak{}.lean}), so the tensor product of this model with any $B$-stable line is again a model. Consequently a vector fixed by $B$ is fixed by $H$, and a connected solvable group preserving a suitable closed subset of such a model is conjugate into $B$ by an element of that subset (\lean{ExtLib/\allowbreak{}Graph\allowbreak{}.lean}).

\emph{Reductivity.} In a reductive group, a connected unipotent subgroup contained in every Borel subgroup containing $T$ is trivial. This is Chevalley's theorem on the radical in the form of Luna~\cite{Lu}: a linear form of extreme weight, semi-invariant under a Borel subgroup containing $T$, and its translates under the normalizer of $T$ are invariant under the subgroup and have no common zero on the model, so the subgroup fixes the model pointwise and its conjugates generate a normal unipotent subgroup (\lean{CechLib/\allowbreak{}Luna\allowbreak{}.lean}). A connected group with central maximal torus is solvable, because a tensor power of a Chevalley vector of a Borel subgroup, twisted by a determinant character, is fixed by the whole group (\lean{ExtLib/\allowbreak{}Cent\allowbreak{}.lean}). A connected normal unipotent subgroup of $Z(d)$ lies in every Borel subgroup of $H$ containing $T$. Hence Levi subgroups are reductive, and for regular $d$ one gets $C_H(T)=T$ (\lean{Shared/\allowbreak{}Red\allowbreak{}.lean}).

\emph{Root groups.} For each root $\alpha$, the Levi subgroup whose roots lie on the line through $\alpha$ has exactly two Borel subgroups containing $T$, namely $P(d)$ and $P(-d)$, exchanged by the nontrivial Weyl element $w$ (\lean{CechLib/\allowbreak{}One\allowbreak{}.lean}). In the model for $P(-d)$ with base point $v$, a linear form detecting the weight of $wv$ gives a homogeneous function on $U(d)$ vanishing only at $1$ (\lean{Shared/\allowbreak{}Sep\allowbreak{}.lean}). By Krull's principal ideal theorem $U(d)$ is one-dimensional, and a coordinate of least degree identifies it with the additive group (\lean{RootCalc/\allowbreak{}Ga\allowbreak{}.lean}). Opposite root groups do not commute, since otherwise one of them would be normal (\lean{Shared/\allowbreak{}RankOne\allowbreak{}.lean}, \lean{Shared/\allowbreak{}RootGroups\allowbreak{}.lean}).

\emph{Assembly.} In each rank one subgroup, the cocycle describing the exchange of opposite root groups in the Gauss decomposition is determined by associativity. This gives the coroot and~\eqref{eq:exch} after rescaling $x_{-\alpha}$, and~\eqref{eq:weyl} follows by continuity (\lean{RootCalc/\allowbreak{}Cocycle\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}Pin\allowbreak{}.lean}). Ordered products of root groups are closed immersions onto dynamic unipotent subgroups, which yields product coordinates and the commutator relations (\lean{RootCalc/\allowbreak{}Emb\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}CoordThm\allowbreak{}.lean}). The given Borel subgroup is $P(d)$ for a regular cocharacter $d$ (\lean{TraceLib/\allowbreak{}Borel\allowbreak{}.lean}), and the roots and coroots form a root datum (\lean{DatumLib/\allowbreak{}DatumOf\allowbreak{}.lean}). The Bruhat decomposition shows that $P$ is a standard parabolic subgroup $P(c)$ (\lean{RootCalc/\allowbreak{}Bruhat\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}Parab\allowbreak{}.lean}), and its unipotent radical is $U(c)$ (\lean{RootCalc/\allowbreak{}Radical\allowbreak{}.lean}).

\subsection{Graded polynomial maps}
The following elementary criterion is used several times.

\begin{lemma}\label{lem:graded}
Let $T$ act diagonally on two affine spaces $k^I$ and $k^J$ through weights, and suppose that some cocharacter is positive on all weights of $k^I$. A $T$-equivariant polynomial map $k^I\to k^J$ whose differential at $0$ is bijective has a $T$-equivariant polynomial inverse.
\end{lemma}

\begin{proof}
Each component of the map is weighted homogeneous. Composing with the inverse of the differential, which preserves weights, we may assume that the differential is the identity. Then each component is $X_i$ plus a polynomial in variables of strictly smaller degree for the cocharacter, and such a map is inverted by induction on the degree (\lean{RootCalc/\allowbreak{}GradedIso\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}EquivIso\allowbreak{}.lean}).
\end{proof}

\section{Extremal functions and big cells}\label{sec:ext}

\subsection{Extremal functions}
For a weight $\mu$, let $H^0(\mu)$ be the space of regular functions $F$ on $G$ with $F(gt)=\mu(t)^{-1}F(g)$ for $t\in T$ and $F(gv)=F(g)$ for $v\in U$. This is the space of global sections of $\Lb(\mu)$ on $G/B$. An element of $H^0(\mu)$ is \emph{extremal} if moreover $F(yg)=F(g)$ for $y\in\Up$.

\begin{lemma}\label{lem:ext}
\begin{enumerate}
\item[(a)] A regular function on $G$ that vanishes on $\Up B$ vanishes on $G$. In particular an extremal function is determined by its value at $1$.
\item[(b)] Let $F\in H^0(\mu)$ be extremal, $\alpha\in\Phi^+$ and $m=\pr{\mu}{\alpha^\vee}$. If $F(1)\ne 0$, then $m\ge 0$. If $m>0$, then $F(n_\alpha)=0$. If $m=0$, then $F(n_\alpha)=F(1)$. In particular $\mu$ is dominant if $F(1)\ne 0$.
\item[(c)] If $F\in H^0(\mu)$ is extremal, $\mu$ is dominant and $\pr{\mu}{\beta^\vee}=0$, then $F(gx_\beta(a))=F(g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The elements $g$ mapping $\Up B$ into its closure form a monoid containing $T$ and the root groups of the simple roots. For a simple root $\alpha$, write $y\in\Up$ as $y'x_\alpha(a)$ with $y'$ in the group generated by the other positive roots, which $n_\alpha$ normalizes. For $a\ne 0$, moving $n_\alpha$ past $x_\alpha(a)$ and applying~\eqref{eq:bruhat2} puts $n_\alpha y$ in $\Up B$. So $n_\alpha$ lies in the monoid, which therefore contains $G$.

(b) By~\eqref{eq:bruhat2} we have $F(x_{-\alpha}(b)n_\alpha)=F(1)\,b^m$ for $b\ne 0$. The left side is a polynomial in $b$. Hence $m\ge 0$ when $F(1)\ne 0$, and evaluating at $b=0$ gives the other two assertions.

(c) For simple $\alpha$, it suffices by~(a) to check $F(vx_\alpha(a))=F(1)$ for $v\in U$. Write $v=x_{-\alpha}(b)v'$ with $v'$ in the group generated by the other negative roots, which $x_\alpha$ normalizes. Then~\eqref{eq:exch} gives the claim when $1+ab\ne 0$, and it follows for all $a$ because both sides are polynomials in $a$. For a positive root $\beta$ that is not simple one argues by induction on the height. Choose a simple root $\alpha$ with $\pr{\alpha}{\beta^\vee}>0$, so that $s_\alpha\beta$ is positive of smaller height. Then $\pr{\mu}{(s_\alpha\beta)^\vee}=\pr{\mu}{\beta^\vee}-\pr{\alpha}{\beta^\vee}\pr{\mu}{\alpha^\vee}$ forces $\pr{\mu}{\alpha^\vee}=0$, and $x_\beta$ is conjugate to $x_{s_\alpha\beta}$ by $n_\alpha$ (\lean{ExtLib/\allowbreak{}Extremal\allowbreak{}.lean}).
\end{proof}

\subsection{Minors}
Choose a basis of $k^n$ consisting of weight vectors for $T$, with weights $\nu_i$. The coefficient of $a^m$ in the entry $(i,j)$ of $x_\beta(a)$ vanishes unless $\nu_i-\nu_j=m\beta$, and for each root some entry with $\nu_i-\nu_j=\beta$ has a nonzero linear coefficient (\lean{ExtLib/\allowbreak{}WtBasis\allowbreak{}.lean}). Let $d$ be a cocharacter nonnegative on $\Phi^+$, grade $k^n$ by $\deg i=\pr{\nu_i}{d}$, and let $U_d^+$ be generated by the root groups with $\pr{\beta}{d}>0$ and $P_d$ by $T$ and those with $\pr{\beta}{d}\le 0$. Elements of $P_d$ preserve the filtration $\{\deg\le m\}$, and elements of $U_d^+$ are unitriangular in the opposite direction. For $g\in G$ let $\Delta_m(g)$ be the principal minor of $g$ on $\{\deg\le m\}$.

\begin{lemma}\label{lem:minors}
\begin{enumerate}
\item[(a)] $\Delta_m$ is an extremal function of weight $\mu_m=-\sum_{\deg i\le m}\nu_i$, with $\Delta_m(1)=1$.
\item[(b)] For $g=yq$ with $y\in U_d^+$ and $q\in P_d$, each entry of $y$ is the quotient of a regular function of $g$ by a minor $\Delta_m(g)$. The factor $y$ depends regularly on $g$ on $U_d^+P_d$, with denominators powers of $\Delta=\prod_m\Delta_m$, where $m$ runs over the degrees that occur.
\item[(c)] For $\alpha\in\Phi^+$, the weight $\sum_m\mu_m$ of $\Delta$ is positive on $\alpha^\vee$ if $\pr{\alpha}{d}>0$ and zero on $\alpha^\vee$ if $\pr{\alpha}{d}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from block triangularity, since a polynomial character of the additive group is trivial. For~(b), multiply $g$ on the right by the adjugate of its principal block on $\{\deg\le\deg j\}$. The entry $(i,j)$ of the result equals $y_{ij}\Delta_{\deg j}(g)$. For each root $\beta$ of $U_d^+$ choose an entry of weight $\beta$ with nonzero linear coefficient along $x_\beta$. These entries define a $T$-equivariant map from $U_d^+$ to affine space with invertible differential at the origin, so by Lemma~\ref{lem:graded} the product coordinates of $y$ are polynomials in them. For~(c), take such an entry $(i,j)$ for $\alpha$ and $m=\deg j$. If $\pr{\mu_m}{\alpha^\vee}=0$, then by~\eqref{eq:bruhat2} the numerator evaluated at $x_{-\alpha}(b)n_\alpha$ is a nonzero multiple of $1/b$, which is impossible for a polynomial. If $\pr{\alpha}{d}=0$, then $x_\alpha$ lies in $P_d$ and fixes $\Delta_m$ on the right, so $\Delta_m(n_\alpha)=1$ and Lemma~\ref{lem:ext}(b) excludes $\pr{\mu_m}{\alpha^\vee}>0$ (\lean{ExtLib/\allowbreak{}Minors\allowbreak{}.lean}, \lean{ExtLib/\allowbreak{}Proj\allowbreak{}.lean}).
\end{proof}

\begin{proposition}\label{prop:hw}
For every dominant weight $\mu$ there is a unique extremal function $F_\mu\in H^0(\mu)$ with $F_\mu(1)=1$. For any weight $\mu$ and any extremal $F\in H^0(\mu)$, either $F=0$, or $\mu$ is dominant and $F=F(1)F_\mu$.
\end{proposition}

\begin{proof}
Let $\omega$ be the fundamental weight of a simple root $\alpha$ and $d=\sum_{\gamma\in\Phi}\pr{\omega}{\gamma^\vee}\gamma^\vee$. For each root $\beta$, $\pr{\beta}{d}$ is a positive rational multiple, depending only on the length of $\beta$, of $\pr{\omega}{\beta^\vee}$, so by Lemma~\ref{lem:minors}(c) the product of minors $\Delta$ is an extremal function of weight $N\omega$ for some $N>0$.

Now suppose $N\mu$ has an extremal function $F'$ with $F'(1)=1$, $N>0$. Applying Lemma~\ref{lem:minors}(b) to a cocharacter positive on $\Phi^+$, and extending $-\mu$ from $T$ to a regular function on $B$ trivial on $U$, we find a rational function on $G$ with value $\mu(t)^{-1}$ at $ytv$, $y\in\Up$, $t\in T$, $v\in U$. Its $N$-th power is $F'$. The coordinate ring of $G$ is smooth, hence integrally closed, so this rational function is regular, and by density it is extremal of weight $\mu$. Products give all dominant weights. Uniqueness and the last assertion follow from Lemma~\ref{lem:ext} (\lean{ExtLib/\allowbreak{}Existence\allowbreak{}.lean}).
\end{proof}

\subsection{Big cells and characters}
Let $\rho$ be the weight with $\pr{\rho}{\alpha^\vee}=1$ for all simple $\alpha$, and let $\delta=\sum_{\beta\in\Phi(\UPp)}\beta$. Then $\pr{\delta}{\alpha^\vee}=0$ for roots $\alpha$ of $L$, since $s_\alpha$ permutes $\Phi(\UPp)$, and $\pr{\delta}{\alpha^\vee}>0$ for the other positive roots (\lean{ExtLib/\allowbreak{}Weights\allowbreak{}.lean}).

\begin{proposition}\label{prop:cell}
\begin{enumerate}
\item[(a)] $D(F_\rho)=\Up B$.
\item[(b)] $D(F_\delta)=\UPp P$. The factorization $g=yq$ with $y\in\UPp$ and $q\in P$ is unique, and $y$ and $q$ depend regularly on $g\in D(F_\delta)$.
\item[(c)] If $\lambda$ is a dominant character of $P$, then $q\mapsto F_\lambda(q^{-1})$ is the unique character of $P$ extending $\lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every $g\in G$ lies in some $\Up wB$ with $w$ the lift of a reduced word in simple reflections. If $F_\mu(w)\ne 0$, comparing left and right translation by $T$ shows $w\mu=\mu$, so the word involves only simple reflections fixing $\mu$. This gives~(a) and, after absorbing the positive root groups of $L$ into $P$, the first part of~(b). For the rest of~(b), apply Lemma~\ref{lem:minors}(b) with $d=-c$ and put $q=y^{-1}g$. For large $N$ the weight $N\delta-\sum_m\mu_m$ is dominant, so $\Delta$ divides $F_\delta^N$. For~(c), Lemma~\ref{lem:ext}(c) shows that $F_\lambda$ is semi-invariant under right translation by $P$. Any character of $P$ is trivial on root groups, because a nowhere vanishing polynomial on the line is constant (\lean{ExtLib/\allowbreak{}Bruhat\allowbreak{}.lean}, \lean{ExtLib/\allowbreak{}Existence\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}Char\allowbreak{}.lean}).
\end{proof}

From now on $\lambda$ is a fixed dominant character of $P$ and $\chi$ its extension to $P$. For $g_0\in G$ put $f_{g_0}(g)=F_\delta(g_0^{-1}g)$, so that $D(f_{g_0})=g_0\UPp P$. These are charts in the sense of Definition~\ref{def:chart}. We call the intersection of one or more such sets a \emph{cell intersection}.

\section{The deformation}\label{sec:deform}

\begin{definition}\label{def:base}
A \emph{base} is a set $V=\{s\in k:h(s)\ne 0\}$, where $h$ is a polynomial with $h(0)=0$ and $h(1)\ne 0$ such that $s^{\pr{\beta}{c}}\ne 1$ for all $s\in V\setminus\{1\}$ and all $\beta\in\Phi(U_P)$. Its regular functions are generated by $s$ and $1/h(s)$. We put $t=s-1$.
\end{definition}

Bases exist: let $N$ be the product of the integers $\pr{\beta}{c}$ for $\beta\in\Phi(U_P)$, write $X^N-1=(X-1)^m h_0$ with $h_0(1)\ne 0$, and take $h=Xh_0$ (\lean{RootCalc/\allowbreak{}Base\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}Deform\allowbreak{}.lean}).

\begin{definition}\label{def:Z}
Let $W=V\times U_P$, with $P$ acting by
\[
q\cdot(s,v)=(s,\ c(s)^{-1}q\,c(s)\,v\,q^{-1}).
\]
The \emph{deformation} is $Z=G\times^P W$, and $\mu\colon Z\to G$ is the map $\mu[g,(s,v)]=g\,c(s)\,v\,g^{-1}$. For $m\ge 0$ we write $\Lb_m=\Lb(\chi^m)$ for the $m$-th tensor power of $\Lb(\lambda)$, and $H^i(Z,\Lb_m)$ for its cohomology.
\end{definition}

The action preserves $U_P$ because $c(s)^{-1}q\,c(s)\,q^{-1}\in U_P$ for $q\in P$. Since $c(s)\cdot c(s)^{-1}q\,c(s)\,v\,q^{-1}=q\,(c(s)v)\,q^{-1}$, the map $\mu$ is well defined. At $s=1$ the action is conjugation, so the fiber of $Z$ over $t=0$ is $G\times^P U_P$.

\begin{proposition}\label{prop:inv}
For $s\in V\setminus\{1\}$ the map $\kappa_s\colon U_P\to U_P$, $\kappa_s(u)=c(s)^{-1}u\,c(s)\,u^{-1}$, is bijective. Its inverse $\kappa_s^{-1}$ is regular on $(V\setminus\{1\})\times U_P$: each matrix entry of $\kappa_s^{-1}(v)$, multiplied by a suitable power of $t$, extends to a regular function on $W$.
\end{proposition}

\begin{proof}
Fix product coordinates on $U_P$ and give the coordinate of $\beta$ the level $\pr{\beta}{c}>0$. The subgroups generated by the root groups of level at least $j$ form a central filtration, and the group law is additive on each graded piece. Conjugation by $c(s)^{-1}$ multiplies the coordinate of $\beta$ by $s^{-\pr{\beta}{c}}$. Hence the $\beta$-coordinate of $\kappa_s(u)$ is $(s^{-\pr{\beta}{c}}-1)u_\beta$ plus a polynomial in the coordinates of lower level (\lean{RootCalc/\allowbreak{}Coords\allowbreak{}.lean}).

A polynomial without zeros on $V\setminus\{1\}$ divides a power of $h\cdot(X-1)$. Thus $s^{-\pr{\beta}{c}}-1=-s^{-\pr{\beta}{c}}(s^{\pr{\beta}{c}}-1)$ is invertible in the ring $R$ of functions on $(V\setminus\{1\})\times U_P$ that become regular on $W$ after multiplication by a power of $t$. Over any $k$-algebra in which these diagonal coefficients are units, the triangular map $\kappa_s$ is an automorphism of the polynomial ring, inverted level by level (\lean{RootCalc/\allowbreak{}Triangular\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}TriangularMap\allowbreak{}.lean}, \lean{RootCalc/\allowbreak{}PolyCoords\allowbreak{}.lean}). Applying the inverse over $R$ to the coordinates of $v$ gives $\kappa_s^{-1}$ (\lean{RootCalc/\allowbreak{}Deform\allowbreak{}.lean}).
\end{proof}

For $s\ne 1$ we have $\kappa_s^{-1}(v)\cdot(s,1)=(s,v)$, so $[g,(s,v)]=[g\,\kappa_s^{-1}(v),(s,1)]$. An element $q=lu$ of $P$ with $l\in L$ and $u\in U_P$ sends $(s,1)$ to $(s,\kappa_s(lul^{-1}))$, so the stabilizer of $(s,1)$ in $P$ is $L$. Informally, this identifies the fiber of $Z$ over $s$ with the affine variety $G/L$. The proof uses only the map $(g,(s,v))\mapsto g\,\kappa_s^{-1}(v)$.

\section{The twisted Frobenius splitting}\label{sec:split}

\subsection{The Cartier trace}
Let $k[X]=k[X_i]_{i\in I}$ be a polynomial ring in finitely many variables, and write $\mathbf{1}$ for the exponent vector with all entries $1$.

\begin{definition}\label{def:trace}
The \emph{trace} $\Tr\colon k[X]\to k[X]$ is the additive map sending $\gamma X^{pd+(p-1)\mathbf{1}}$ to $\gamma^{1/p}X^d$ for $\gamma\in k$ and killing all other monomials.
\end{definition}

This is the Cartier operator on top forms, written in coordinates. It satisfies $\Tr(g^pf)=g\Tr(f)$. The Lean development works mostly with the $k$-linear map $f\mapsto\Tr(f)^p$. For a family $y=(y_i)_{i\in I}$ of polynomials, let $\Jac(y)=\det(\partial_jy_i)$ and write $f(y)$ for the result of substituting $y_i$ for $X_i$.

\begin{lemma}\label{lem:trace}
For every family $y$ and every $f\in k[X]$, $\Tr(\Jac(y)\,f(y))=\Jac(y)\,(\Tr f)(y)$.
\end{lemma}

\begin{proof}
Write a one-form as a vector $(\omega_j)_{j\in I}$ and the wedge product of a family of $|I|$ one-forms as the determinant of the matrix they form. The trace kills every partial derivative. If all forms in a family are closed and one of them is $dh$, the wedge product is a sum of partial derivatives, because the remaining terms in the Leibniz rule cancel in pairs by closedness. So its trace vanishes, and the trace of a wedge product of closed forms depends only on their classes modulo exact forms.

By linearity over $p$-th powers it suffices to treat $f=X^e$. Then $\Jac(y)\,y^e$ is the wedge product of the closed forms $y_i^{e_i}dy_i$. If some $e_i\not\equiv p-1\pmod p$, that form is exact and both sides vanish. Otherwise, again by linearity over $p$-th powers, we may take all $e_i=p-1$. For every polynomial $g$, the form $g^{p-1}dg$ differs from $\sum_j(\partial_jg)^pX_j^{p-1}dX_j$ by an exact form. This holds for constants and variables, passes to products with a variable, and passes to sums because the difference $(g+g')^{p-1}d(g+g')-g^{p-1}dg-g'^{p-1}dg'$ is the differential of the reduction modulo $p$ of the integral polynomial $((g+g')^p-g^p-g'^p)/p$. Replacing each form by this representative turns the wedge product into $\Jac(y)^pX^{(p-1)\mathbf{1}}$, whose trace is $\Jac(y)$ (\lean{TraceLib/\allowbreak{}Trace\allowbreak{}.lean}, \lean{TraceLib/\allowbreak{}Jacobian\allowbreak{}.lean}).
\end{proof}

The trace extends to rational functions by $\Tr(f/Q^p)=\Tr(f)/Q$, so it preserves every localization of $k[X]$. Partial derivatives, the chain rule and Lemma~\ref{lem:trace} extend as well. In particular $\Tr$ commutes with every rational change of coordinates whose Jacobian determinant is $1$ (\lean{TraceLib/\allowbreak{}RatCalc\allowbreak{}.lean}). Finally, the restriction of $\Tr(X_i^{p-1}f)$ to the hyperplane $X_i=0$ is the trace, in the remaining variables, of the restriction of $f$ (\lean{TraceLib/\allowbreak{}ChartCalc\allowbreak{}.lean}).

\subsection{The splitting function}
Let $w_0\in G$ be a lift of the longest element of the Weyl group, let $F=F_{(p-1)\rho}$, and put $\varphi(g)=F(w_0^{-1}g\,w_0)$. Then $\varphi$ is invariant under right translation by $\Up$ and left translation by $U$.

For a word $(\alpha_1,\dots,\alpha_N)$ in simple roots, the \emph{roots of the word} are $\gamma_1=\alpha_1$ and $\gamma_j=s_{\alpha_1}\cdots s_{\alpha_{j-1}}\alpha_j$. For every cocharacter there is a word whose roots enumerate, without repetition, the positive roots on which the cocharacter is positive: choose a simple root $\alpha$ on which it is positive and continue with its reflection by $s_\alpha$ (\lean{TraceLib/\allowbreak{}DatumWords\allowbreak{}.lean}). Applied to the cocharacter $w_0^{-1}(c)$, this gives a word whose roots $\gamma_1,\dots,\gamma_N$ enumerate $-w_0^{-1}\Phi(\UPp)$. Put $\beta_j=-w_0\gamma_j\in\Phi(\UPp)$ and define product coordinates
\[
y(a)=x_{\beta_1}(a_1)\cdots x_{\beta_N}(a_N)\in\UPp,\qquad v(u)=x_{-\beta_N}(u_N)\cdots x_{-\beta_1}(u_1)\in U_P.
\]

\begin{proposition}[after Kumar, Lauritzen and Thomsen]\label{prop:klt}
The function $(a,u)\mapsto\varphi(y(a)\,v(u)\,y(a)^{-1})$ is a polynomial whose trace is a nonzero constant.
\end{proposition}

This is the computation behind~\cite[Theorem~4]{KLT}.

\begin{proof}
Put $m=p-1$. Conjugating by $w_0^{-1}$ rescales each coordinate by a nonzero constant, which changes a constant trace by a nonzero constant. So it suffices to prove the claim for $F(y'(a)v'(u)y'(a)^{-1})$ with $y'(a)=x_{-\gamma_1}(a_1)\cdots x_{-\gamma_N}(a_N)$ and $v'(u)=x_{\gamma_N}(u_N)\cdots x_{\gamma_1}(u_1)$. By right invariance under $U$ this equals $Q(a,u)=F(y'(a)v'(u))$.

\emph{One step.} Let $\alpha$ be simple and $z\in G$. For $\xi\ne 0$, \eqref{eq:weyl} gives $x_\alpha(\xi)=h_\alpha(\xi)\,n_\alpha\,x_\alpha(-\xi)\,x_{-\alpha}(1/\xi)$. Moving the factors past $n_\alpha$ yields $F(z\,x_\alpha(\xi))=\xi^mF(z\,x_{-\alpha}(\epsilon/\xi)\,n_\alpha)$ for a constant $\epsilon$. Likewise~\eqref{eq:bruhat1} gives $F(x_{-\alpha}(\xi)\,z)=(-\xi)^mF(n_\alpha\,x_\alpha(1/\xi)\,z)$, since $F$ transforms on the left under $T$ as on the right. If polynomials satisfy $R(\xi)=\epsilon'\xi^mR'(\epsilon/\xi)$ for $\xi\ne 0$, the coefficient of $\xi^m$ in $R$ is $\epsilon'R'(0)$. Thus taking the coefficient of $\xi^m$ replaces $x_\alpha(\xi)$ on the right by $n_\alpha$, and $x_{-\alpha}(\xi)$ on the left by $n_\alpha$ up to sign.

\emph{The chain.} Suppose the factors $x_{\gamma_1},\dots,x_{\gamma_{j-1}}$ have been replaced by $M=n_{\alpha_1}\cdots n_{\alpha_{j-1}}$. Since $x_{\gamma_j}(\xi)M=Mx_{\alpha_j}(\epsilon''\xi)$, taking the coefficient of $u_j^m$ replaces $x_{\gamma_j}(u_j)M$ by a nonzero multiple of $Mn_{\alpha_j}$. On the left the same procedure runs in the mirror order. Hence the coefficient of $\prod_j a_j^mu_j^m$ in $Q$ is a nonzero multiple of $F(z_0)$ with $z_0=n_{\alpha_N}\cdots n_{\alpha_1}\,n_{\alpha_1}\cdots n_{\alpha_N}$. As each $n_\alpha^2$ lies in $T$ and $n_\alpha$ normalizes $T$, the element $z_0$ lies in $T$ and $F(z_0)\ne 0$ (\lean{TraceLib/\allowbreak{}Chain\allowbreak{}.lean}, \lean{TraceLib/\allowbreak{}ParabolicSplit\allowbreak{}.lean}).

\emph{The degree bound.} Let $\ell_j=-\pr{\beta_j}{c}>0$ and let $e=-w_0^{-1}(c)$. Then $e$ is nonpositive on $\Phi^+$ and $\pr{\gamma_j}{e}=-\ell_j$. Put $A=-\pr{m\rho}{e}$. Since $2\rho=\sum_{\Phi^+}\beta$, we have $2A=m\sum_j\ell_j$. The function $F$ is multiplied by $s^A$ under left or right translation by $e(s)$. Moreover, for all $z,g\in G$ the function $s^AF(z\,e(s)\,g)$ is a polynomial in $s$. Indeed, the coefficients of the Laurent expansion in $s$ are regular in $g$, so it suffices to check this for $g=w_0y_0b_0$ with $y_0\in\Up$ and $b_0\in B$. Moving $e(s)$ past $w_0$ gives a cocharacter $e'$ that is nonnegative on $\Phi^+$ and satisfies $\pr{m\rho}{e'}=A$. So $e'(s)\,y_0\,e'(s)^{-1}$ extends to $s=0$, and $s^AF(z\,e(s)\,g)$ is a constant multiple of $F(z\,w_0\,e'(s)\,y_0\,e'(s)^{-1})$ (\lean{TraceLib/\allowbreak{}SplitBasic\allowbreak{}.lean}).

Scaling each $u_j$ by $s^{-\ell_j}$ replaces $v'(u)$ by $e(s)v'(u)e(s)^{-1}$, so $s^AQ$ becomes $F(y'(a)\,e(s)\,v'(u))$. Therefore every monomial of $Q$ has weighted degree at most $2A$ in the variables $u_j$, with weights $\ell_j$. Scaling each $a_j$ by $s^{-\ell_j}$ turns $s^AQ$ into $F(y'(a)\,e(s)\,v'(u))$ as well, so the same bound holds in the variables $a_j$. Both bounds equal the weighted degrees of $\prod_j a_j^mu_j^m$. Any other monomial $X^{pd+m\mathbf{1}}$ would exceed one of them, so $\Tr(Q)^p$ is the nonzero coefficient computed above (\lean{TraceLib/\allowbreak{}ParabolicSplit\allowbreak{}.lean}, \lean{TraceLib/\allowbreak{}TraceCoeff\allowbreak{}.lean}).
\end{proof}

\subsection{Charts of the deformation}
For $g_0\in G$, the chart of $Z$ centered at $g_0$ sends $(t,a,u)$ with $t+1\in V$ to $[g_0y(a),(t+1,v(u))]$. For $g\in G$ and $g\,y(a)=y(a')q$ with $q\in P$, the transition map $\theta_g$ sends $(t,a,u)$ to $(t,a',u')$, where $(t+1,v(u'))=q\cdot(t+1,v(u))$. It expresses the chart centered at $g_0g$ in the chart centered at $g_0$ (\lean{TraceLib/\allowbreak{}Charts\allowbreak{}.lean}).

\begin{lemma}\label{lem:jac}
Every transition map $\theta_g$ has Jacobian determinant $1$.
\end{lemma}

\begin{proof}
Left translations in $\UPp$ and right translations in $U_P$ are triangular with diagonal entries $1$, so their Jacobian determinant is $1$. If $g\,y(a)=y(a')q$, then $\theta_g$ composed with left translation by $y(a)$ is left translation by $y(a')$ composed with $\theta_q$. This reduces the claim to $\theta_q$ at points $(t,0,u)$. There the Jacobian is block triangular. The action of $q$ on the fiber intertwines right translation by $v(u)$ with right translation by $q\,v(u)\,q^{-1}$, so we may take $u=0$. For fixed $t$, the Jacobian determinant of $\theta_q$ at $(t,0,0)$ is a homomorphism $P\to k^\times$. It is trivial on root groups, because every element of $(k,+)$ has order dividing $p$. An element $\tau\in T$ scales $a_j$ by $\beta_j(\tau)$ and $u_j$ by $\beta_j(\tau)^{-1}$, so the homomorphism is trivial on $T$ as well (\lean{TraceLib/\allowbreak{}TraceJac\allowbreak{}.lean}).
\end{proof}

This lemma plays the role of the triviality of the canonical bundle of $G\times^P U_P$~\cite[Lemma~4]{KLT}.

\subsection{The operator}

\begin{proposition}\label{prop:psi}
There is an operator $\psi$ with the following properties, for every cell intersection $D(f)$.
\begin{enumerate}
\item[(a)] $\psi$ maps sections of $\Lb_{pm}$ on $Z$ over $D(f)$ to sections of $\Lb_m$. It is additive and compatible with restriction, and $\psi(A^pF)=A\,\psi(F)$ for every section $A$ of any $\Lb_{m'}$.
\item[(b)] $\psi(t^{p-1})=1+tb$ for a global function $b$ on $Z$, that is, a section of $\Lb_0$ over $G$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\eta\in k^\times$ be the constant trace in Proposition~\ref{prop:klt}. In the chart centered at $g_0$ consider $\Tr(\eta^{-p}(\varphi\circ\mu)F)$. If $F$ is a section of $\Lb_{pm}$, its expression in the chart centered at $g_0g$ is $\chi(q)^{-pm}$ times its expression in the chart centered at $g_0$ composed with $\theta_g$, where $g\,y(a)=y(a')q$ as above. By Lemmas~\ref{lem:trace} and~\ref{lem:jac} the two traces differ by $\chi(q)^{-m}$. Define $\psi(F)(g,w)$ to be the value at $(g,w)$ of the trace in the chart centered at $g$. Taking $g_0$ to be the center of one of the cells defining $D(f)$ shows that $\psi(F)$ is regular over $D(f)$, and taking $g=q$ shows that it transforms by $\chi^m$. The remaining properties in~(a) are inherited from $\Tr$ (\lean{TraceLib/\allowbreak{}TraceOp\allowbreak{}.lean}).

For~(b), in the chart centered at $1$ the restriction of $\psi(t^{p-1})$ to $t=0$ is $\eta^{-1}$ times the trace of Proposition~\ref{prop:klt}, hence $1$. Any two translates of the big cell meet, so the same holds in every chart. In each chart the quotient $(\psi(t^{p-1})-1)/t$ is therefore regular. These quotients glue to a $P$-invariant regular function $b$ on $G\times W$, using finitely many translates $f_i$ of $F_\delta$ and regular functions $d_i$ on $G$ with $\sum_i d_if_i=1$, as in Section~\ref{sec:vanish} (\lean{TraceLib/\allowbreak{}TraceMain\allowbreak{}.lean}).
\end{proof}

\section{Vanishing on \texorpdfstring{$G\times^P U_P$}{G x U}}\label{sec:vanish}

Fix a base $V$. In this section, cohomology on $Z$ means \v{C}ech cohomology for the cover chosen next.

\subsection{The cover and acyclicity away from \texorpdfstring{$t=0$}{t=0}}
The left translates of $F_\delta$ span a finite-dimensional space. Choose $g_1,\dots,g_N\in G$ such that the functions $f_j=f_{g_j}$ form a basis of it. The charts $D(f_j)/P$ cover $G/P$, since $f_g(g)=1$. For a set $S$ of indices put $f_S=\prod_{j\in S}f_j$. Each $g\in D(f_j)$ is uniquely $g=\sigma_j(g)\,\pi_j(g)$ with $\sigma_j(g)\in g_j\UPp$ and $\pi_j(g)\in P$. The function $\ell_j(g)=F_\lambda(g_j^{-1}g)$ is a global section of $\Lb(\lambda)$ on $G/P$ equal to $1$ on $g_j\UPp$, and likewise $f_j$ is a global section of $\Lb(\delta)$ (\lean{CechLib/\allowbreak{}Cells\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}Setup\allowbreak{}.lean}).

\begin{lemma}\label{lem:acyc}
For every $m\ge 0$ and $i>0$, every cocycle of degree $i$ with values in $\Lb_m$ on $Z$ becomes a coboundary after multiplication by some power of $t$.
\end{lemma}

\begin{proof}
The vectors $(f_j(y))_j$ for $y\in G$ span $k^N$. Writing the standard basis vectors as combinations of finitely many of them, we obtain regular functions $d_j$ on $G$, each a linear combination of functions $g\mapsto F_\delta(g^{-1}y_0)$, with
\[
\sum_j d_j(g)\,f_j(y)=F_\delta(g^{-1}y)\qquad(g,y\in G).
\]
Since $L$ normalizes $\UPp$, we have $F_\delta(lg)=F_\delta(l)F_\delta(g)$ for $l\in L$ and $g\in\UPp P$, hence for all $g\in G$. Thus $d_j(gl)=F_\delta(l)^{-1}d_j(g)$ for $l\in L$.

By Proposition~\ref{prop:inv} there is $e>0$ such that each function $\omega_j(g,(s,v))=t^e\,d_j(g\,\kappa_s^{-1}(v))$, extended by $0$ at $s=1$, is regular on $G\times W$. For $s\ne 1$,
\[
\sum_j f_j(g)\,\omega_j(g,(s,v))=t^e\,F_\delta(\kappa_s^{-1}(v)^{-1})=t^e,
\]
because $F_\delta$ equals $1$ on $U_P$. Each product $f_j\omega_j$ is a function on $Z$. Indeed, if $q=lr$ with $l\in L$ and $r\in U_P$, and $q\cdot(s,v)=(s,v')$, then $q\,\kappa_s^{-1}(v)=\kappa_s^{-1}(v')\,l$, since $l$ commutes with $c(s)$, and the two transformation factors cancel.

Now let $x$ be a cocycle, and choose $K$ such that $f_S^Kx_S$ extends to $G\times W$ for every $S$. For $j\notin S$ the section $(f_j\omega_j)^{K+1}x_{S\cup\{j\}}$ extends over $D(f_S)$. A power $t^{eE_0}$ of $t^e=\sum_j f_j\omega_j$ is a combination of the $(f_j\omega_j)^{K+1}$ with coefficients that are global functions on $Z$. The standard contracting homotopy of the \v{C}ech complex attached to such a partition of unity writes $t^{eE_0}x$ as a coboundary (\lean{CechLib/\allowbreak{}Acyc\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}PartSec\allowbreak{}.lean}).
\end{proof}

\subsection{A uniform annihilator}

\begin{lemma}\label{lem:cellfin}
There are finitely many global sections $A_l$ of powers $\Lb(d_l\delta)$ on $G/P$ such that, for every $j$, every regular function on $g_j\UPp$ is the restriction of a linear combination of products $A_l\prod_{j'}f_{j'}^{\nu_{j'}}$ of one common degree.
\end{lemma}

\begin{proof}
Grade the coordinate ring of $\UPp$ by the positive weights $-\pr{\beta}{c}$. The span of the restrictions of the $f_{j'}$ to $g_j\UPp$ is stable under the scaling action induced by conjugation with $c(s)^{-1}$, so it contains the homogeneous components of its elements. If $y\in\UPp$ and every $f_{j'}$ takes the same value at $g_jy$ and at $g_j$, then $F_\delta(gy)=F_\delta(g)$ for all $g\in G$. The stabilizer of the line through $F_\delta$ under right translation contains $P$. If a Weyl group element $w$ lies in it, then $F_\delta(w)\ne 0$, so $w\in P$ as in the proof of Proposition~\ref{prop:cell}. By the Bruhat decomposition $G=\bigcup_w BwB$ (\lean{RootCalc/\allowbreak{}Bruhat\allowbreak{}.lean}) the stabilizer is $P$, and $y\in\UPp\cap P=\{1\}$. By the Nullstellensatz a power of each coordinate lies in the ideal generated by the homogeneous components of positive degree, and the graded Nakayama lemma shows that the coordinate ring is a finite module over the algebra generated by the restrictions of the $f_{j'}$ (\lean{CechLib/\allowbreak{}GradedFin\allowbreak{}.lean}). Any regular function on $g_j\UPp$, pulled back along $\sigma_j$ and multiplied by a power of $f_j$, extends to a global section of a power of $\Lb(\delta)$. We take such extensions of finitely many module generators for all charts, and equalize degrees by multiplying with powers of $f_j$ (\lean{CechLib/\allowbreak{}CellFin\allowbreak{}.lean}).
\end{proof}

\begin{lemma}[after Serre]\label{lem:serre}
Let $\mathcal{R}$ be a noetherian ring and $M$ a finitely generated graded module over $\mathcal{R}[X_1,\dots,X_N]$. For each cohomological degree and each graded piece, the cohomology of the augmented \v{C}ech complex of $M$ with respect to $X_1,\dots,X_N$ is a finitely generated $\mathcal{R}$-module.
\end{lemma}

Compare~\cite[no.~63, Proposition~3(b)]{FAC}.

\begin{proof}
For a free graded module of finite rank, the complex decomposes by multidegree. It is contractible in every multidegree with a nonnegative exponent, and only finitely many multidegrees of fixed total degree have all exponents negative (\lean{CechLib/\allowbreak{}Free\allowbreak{}.lean}). In general, map a free module onto $M$. Its kernel is again finitely generated, and the long exact sequence gives the claim by descending induction on the cohomological degree (\lean{CechLib/\allowbreak{}Cech\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}Serre\allowbreak{}.lean}).
\end{proof}

\begin{proposition}\label{prop:uniform}
For every $i>0$ there is $E\ge 0$ such that $t^E$ kills $H^i(Z,\Lb_m)$ for all $m\ge 0$.
\end{proposition}

\begin{proof}
Work in the ring of polynomials in an auxiliary variable $\zeta$ whose coefficients are functions on $G\times W$, the exponent of $\zeta$ recording the twist $m$. Let $\mathcal{R}$ be the $k$-algebra generated by $s$, $1/h(s)$, the matrix entries of $\mu$ and of its inverse, and the elements $\ell_j\zeta$. It is noetherian. Let $M$ be the graded $\mathcal{R}[X_1,\dots,X_N]$-module whose degree $d$ part is the $\mathcal{R}$-span of the products $A_l\prod_j f_j^{\nu_j}$ with $d_l+\sum_j\nu_j=d$, for the $A_l$ of Lemma~\ref{lem:cellfin}, where $X_j$ acts by multiplication with $f_j$. The coefficient of $\zeta^m$ in an element of degree $d$ is a global section of $\Lb(m\lambda+d\delta)$ on $Z$ (\lean{CechLib/\allowbreak{}TwistModule\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}RingSys\allowbreak{}.lean}).

For nonempty $S$, sending a fraction $\sum_m M_m\zeta^m/f_S^K$ of degree $0$ to the family $(M_m/f_S^K)_m$ identifies the degree $0$ part of the localization of $M$ at $f_S$ with the direct sum over $m$ of the sections of $\Lb_m$ over $D(f_S)$. To see surjectivity, fix $j\in S$. On $g_j\UPp\times W$ we have $v=c(s)^{-1}g^{-1}\mu[g,(s,v)]\,g$, so every regular function there is a sum of products of a function on $g_j\UPp$ and an element of $\mathcal{R}$ of twist $0$. By Lemma~\ref{lem:cellfin} such a function is the restriction of an element of $M$ of twist $0$. Given a section $F$ of $\Lb_m$ over $D(f_S)$, represent $f_S^KF$ on the slice in this way by an element of degree $d$, multiply by $(\ell_j\zeta)^m$ and by $f_{S\setminus\{j\}}^d$, and divide by $f_S^{K+d}$. The result agrees with $F$ on the slice, where $f_j$ and $\ell_j$ equal $1$, and hence on $D(f_S)$.

Thus the degree $0$ part of the \v{C}ech cohomology of $M$ in degree $i$ is $\bigoplus_m H^i(Z,\Lb_m)$. It is a finite $\mathcal{R}$-module by Lemma~\ref{lem:serre}, and each of its elements is killed by a power of $t$ by Lemma~\ref{lem:acyc}. One power therefore kills the whole module (\lean{CechLib/\allowbreak{}Bridge\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}Uniform\allowbreak{}.lean}).
\end{proof}

\subsection{Iterating the twisted Frobenius map}

\begin{proposition}\label{prop:vanishZ}
$H^i(Z,\Lb(\lambda))=0$ for all $i>0$.
\end{proposition}

\begin{proof}
Fix $i>0$ and let $E$ be as in Proposition~\ref{prop:uniform}. The map $\Theta(x)=t^{p-1}x^p$ sends cochains with values in $\Lb_m$ to cochains with values in $\Lb_{pm}$. Both $\Theta$ and the operator $\psi$ of Proposition~\ref{prop:psi} commute with the \v{C}ech differential, and $\psi(\Theta(x))=x\,\psi(t^{p-1})=(1+tb)x$.

Suppose $\Theta(x)$ is a coboundary. Then so is $(1+tb)x$, and so is $t^Ex$. From $t^{E'}x=t^{E'}(1+tb)x-b\,t^{E'+1}x$ we deduce by descending induction on $E'$ that $x$ is a coboundary.

The $E$-fold iterate is $\Theta^E(x)=t^{p^E-1}x^{p^E}$. Here $x^{p^E}$ is a cocycle with values in $\Lb_{mp^E}$ and $p^E-1\ge E$, so $\Theta^E(x)$ is a coboundary. Descending one step at a time, $x$ is a coboundary. Take $m=1$ (\lean{CechLib/\allowbreak{}Frob\allowbreak{}.lean}).
\end{proof}

\subsection{The fiber and other covers}

\begin{lemma}\label{lem:cover}
Let $W_0$ be any $P$-variety and $\chi_0$ any function on $P$. If the higher \v{C}ech cohomology of $\Lb(\chi_0)$ on $G\times^P W_0$ vanishes for one cover of $G/P$, then it vanishes for every cover.
\end{lemma}

\begin{proof}
Let $D(f_0)$ be an intersection of one or more charts, with retraction $\pi$ onto $P$, and let $(D(f'_j)/P)$ be any cover. By the Nullstellensatz some power of $f_0$ lies in the ideal generated by the $f'_j$. Dividing by this power and evaluating on the slice $\pi^{-1}(1)$ gives a partition of unity $1=\sum_j f'_j\omega'_j$ over $D(f_0)$ with $P$-invariant summands. As in Lemma~\ref{lem:acyc}, the augmented \v{C}ech complex of the cover over $D(f_0)$ is exact. Now consider the double complex of sections over intersections of members of two covers. All its rows and columns except the two outer ones, which are the \v{C}ech complexes of the two covers, are exact. Dimension shifting transfers vanishing from one outer complex to the other (\lean{CechLib/\allowbreak{}Cover\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}Indep\allowbreak{}.lean}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
The extension $\chi$ of $\lambda$ exists and is unique by Proposition~\ref{prop:cell}(c). Over each $D(f_S)$ with $S$ nonempty, multiplication by $t$ is injective on sections of $\Lb_1$ on $Z$, and restriction to $s=1$ identifies their quotient by $t$ with the sections of $\Lb(\lambda)$ on $G\times^P U_P$. Both facts are checked in the trivialization over a chart containing $D(f_S)$. The long exact sequence and Proposition~\ref{prop:vanishZ} in degrees $i$ and $i+1$ give vanishing on $G\times^P U_P$ for the cover $(D(f_j)/P)$ (\lean{CechLib/\allowbreak{}Exact\allowbreak{}.lean}, \lean{CechLib/\allowbreak{}Fiber\allowbreak{}.lean}). Lemma~\ref{lem:cover} extends it to every cover.
\end{proof}

\section{Good characteristic}\label{sec:good}

We now construct $P$-equivariant isomorphisms of $U_P$ with $(\g/\pp)^*$ and with $\uu_P$ when $p$ is good.

\subsection{Good primes}

\begin{lemma}\label{lem:good}
The prime $p$ is good for $G$ if and only if $p$ exceeds every coefficient of every root in the basis of simple roots. Equivalently, for each irreducible component of $\Phi$, $p$ exceeds $1$ in type $A$, $2$ in types $B$, $C$, $D$, $3$ in types $E_6$, $G_2$, $4$ in types $E_7$, $F_4$ and $6$ in type $E_8$.
\end{lemma}

\begin{proof}
The root datum is read as a root pairing in the sense of Mathlib (\lean{DatumLib/\allowbreak{}DatumBridge\allowbreak{}.lean}), and each connected component of its Dynkin diagram has one of the classical or exceptional types, by the classification in the Tau Ceti library. For each type we exhibit the coefficients of the highest root. They are certified by a sequence of simple reflections leading to them from a simple root of maximal length, together with the fact that a long dominant root supported on a whole component dominates every positive root of that component (\lean{DatumLib/\allowbreak{}HighestRootCriterion\allowbreak{}.lean}, \lean{DatumLib/\allowbreak{}ClassicalTop\allowbreak{}.lean}, \lean{DatumLib/\allowbreak{}ExceptionalTop\allowbreak{}.lean}). Inspection of these coefficients shows that every prime not exceeding the largest of them divides one of them (\lean{DatumLib/\allowbreak{}GoodPrimes\allowbreak{}.lean}).
\end{proof}

\subsection{The trace pairing}
Let $\sigma$ be a finite-dimensional representation of $G$ with a basis of weight vectors for $T$, of weights $\nu_i$, such that $\sigma(x_\alpha(a))$ depends polynomially on $a$. The coefficient of $a^j$ shifts weights by $j\alpha$. Write $E_\alpha$ for the coefficient of $a$.

\begin{lemma}\label{lem:pair}
For every root $\alpha$, $\tr(E_\alpha E_{-\alpha})$ is the image in $k$ of the integer $\sum_i\lfloor m_i/2\rfloor\,m_i$, where $m_i=\pr{\nu_i}{\alpha^\vee}$. If $\beta\ne-\alpha$, then $\tr(E_\alpha E_\beta)=0$.
\end{lemma}

\begin{proof}
Only products of coefficients of equal order contribute to diagonal entries. Apply $\sigma$ to~\eqref{eq:exch} with $b=1$ and compare the $i$-th diagonal entries. This gives $(1+a)^{m_i}Q_-(a)=Q_+(a)$, where $Q_-$ and $Q_+$ are polynomials with constant term $1$ whose linear coefficients are $(E_{-\alpha}E_\alpha)_{ii}$ and $(E_\alpha E_{-\alpha})_{ii}$. Comparing linear coefficients,
\[
(E_\alpha E_{-\alpha})_{ii}-(E_{-\alpha}E_\alpha)_{ii}=m_i.
\]
Multiply by $\lfloor m_i/2\rfloor$ and sum over $i$. Since $E_\alpha$ raises $m_i$ by $2$, we have $\sum_i\lfloor m_i/2\rfloor(E_{-\alpha}E_\alpha)_{ii}=\sum_i(\lfloor m_i/2\rfloor-1)(E_\alpha E_{-\alpha})_{ii}$, and the claim follows. The second assertion holds because $E_\alpha E_\beta$ shifts weights by $\alpha+\beta\ne 0$ (\lean{DatumLib/\allowbreak{}TracePair\allowbreak{}.lean}).
\end{proof}

For a finite set $O$ of weights stable under the Weyl group, the integer $I_O(\alpha)=\sum_{\nu\in O}\lfloor\pr{\nu}{\alpha^\vee}/2\rfloor\pr{\nu}{\alpha^\vee}$ equals $\frac12\sum_{\nu\in O}\pr{\nu}{\alpha^\vee}^2$, the \emph{Dynkin index} of $O$ at $\alpha$. It is invariant under the Weyl group.

\subsection{Choice of weights}
Call a dominant weight $\omega$ \emph{quasi-minuscule} if the only $\beta\in\Phi^+$ for which $\pr{\omega}{\beta^\vee}\ge 2$ can hold is $\beta=\omega$. This includes the minuscule weights.

\begin{lemma}\label{lem:orbs}
Suppose $p$ is good for $G$. There are finitely many quasi-minuscule weights $\omega_l$ with Weyl orbits $O_l$, none containing $0$, such that for every root $\alpha$ there is an index $l$ with $p\nmid I_{O_l}(\alpha)$ and $I_{O_{l'}}(\alpha)=0$ for all $l'\ne l$.
\end{lemma}

\begin{proof}
We choose one weight $\omega$ for each irreducible component of $\Phi$, vanishing on the coroots of the other components. Its orbit $O$ then has $I_O(\alpha)=0$ at the roots of the other components. In types $A$ to $D$ take for $\omega$ the first fundamental weight, which exists because $G$ is simply connected. In types $E$, $F$ and $G$ take the highest short root. A dominant root of minimal length in its component is quasi-minuscule. Since every root is conjugate to a simple root, it suffices to bound $I_O(\alpha)$ for simple $\alpha$.
\begin{itemize}
\item In types $A$, $C$ and $D$ the orbit is minuscule. In type $B$, $\omega$ is the highest short root. Explicit models of these orbits give the indices $1$ in type $A$, $2$ in type $D$, $2$ at long and $4$ at short roots in type $B$, and $2$ at short and $1$ at long roots in type $C$ (\lean{DatumLib/\allowbreak{}WeightModels\allowbreak{}.lean}).
\item In type $E$ the orbit is the set of roots of the component. For the highest root $\theta$ and every other positive root $\gamma$, $\pr{\gamma}{\theta^\vee}\in\{0,1\}$. Summing over all roots $\gamma$, we get $\sum_\gamma\pr{\gamma}{\theta^\vee}^2=4(\pr{\rho}{\theta^\vee}+1)$ and the index is $2(\pr{\rho}{\theta^\vee}+1)$. It divides $6^3$ in types $E_6$ and $E_7$ and $30^3$ in type $E_8$ (\lean{DatumLib/\allowbreak{}SpringerWeights\allowbreak{}.lean}).
\item In types $F_4$ and $G_2$ the short roots are listed explicitly, and each index divides $6^3$.
\end{itemize}
In every case $I_O(\alpha)$ is positive and its prime factors are at most the bound of Lemma~\ref{lem:good} for that type. The finite checks for the exceptional types are carried out by evaluation in the Lean kernel (\lean{DatumLib/\allowbreak{}OrbitWeights\allowbreak{}.lean}).
\end{proof}

\begin{proposition}\label{prop:rep}
If $p$ is good for $G$, there is a representation $\sigma$ as above with $\tr(E_\alpha E_{-\alpha})\ne 0$ for every root $\alpha$.
\end{proposition}

\begin{proof}
Let $\omega$ be one of the weights of Lemma~\ref{lem:orbs} and $O$ its orbit, and let $G$ act by left translation on the span of the left translates of $F_\omega$. This is a finite-dimensional rational representation with a weight basis (\lean{DatumLib/\allowbreak{}FnRep\allowbreak{}.lean}), contained in $H^0(\omega)$. If $F\in H^0(\omega)$ is nonzero of weight $\nu$, its restriction to $\Up$ is a polynomial of weight $\omega-\nu$ in product coordinates. Hence $\omega-\nu$ is a sum of positive roots, and if $\nu=\omega$ then $F$ is constant on $\Up$. So $\omega$ occurs once.

The only dominant weight $\nu\ne\omega$ such that $\omega-\nu$ is a sum of positive roots is $\nu=0$. Indeed, by Stembridge's lemma, available in the Tau Ceti library, there is $\beta\in\Phi^+$ such that $\nu+\beta$ is dominant and still lies below $\omega$. If $\nu+\beta=\omega$, then $\pr{\omega}{\beta^\vee}\ge 2$, so $\beta=\omega$ and $\nu=0$. Otherwise $\nu+\beta=0$ by induction, which is impossible for dominant $\nu$.

The weights of the representation and their multiplicities are invariant under the Weyl group. Therefore its nonzero weights are exactly the elements of $O$, each with multiplicity one, and the integer of Lemma~\ref{lem:pair} is $I_O(\alpha)$. In the direct sum of these representations over all $l$, exactly one summand contributes at each root (\lean{DatumLib/\allowbreak{}OrbRep\allowbreak{}.lean}).
\end{proof}

\subsection{Equivariance}
Fix a representation $\sigma$ as above. Let $d\sigma$ be the linear map from $\g$ to the endomorphisms of $\sigma$ with $d\sigma(e_\alpha)=E_\alpha$ that vanishes on $\operatorname{Lie}(T)$ (\lean{DatumLib/\allowbreak{}LieCoord\allowbreak{}.lean}). Say that an endomorphism is \emph{raising} if all its nonzero entries shift weights by some $\nu$ with $\pr{\nu}{c}>0$, and \emph{weakly raising} if $\pr{\nu}{c}\ge 0$. Let $\mathcal{N}$ be the space of endomorphisms $A$ with $\tr(A)=0$ and $\tr(B'A)=0$ for every raising $B'$.

For $q\in P$ the endomorphism $\sigma(q)$ is weakly raising, so conjugation by $\sigma(q)$ preserves $\mathcal{N}$. For $u\in U_P$, $\sigma(u)-1$ is raising, hence $\tr(\sigma(u)A)=0$ for $A\in\mathcal{N}$. Each $E_\alpha$ with $\pr{\alpha}{c}\ge 0$ lies in $\mathcal{N}$, so $d\sigma(\pp)\subset\mathcal{N}$.

\begin{lemma}\label{lem:compat}
For $q\in P$ and $X\in\g$, the difference $d\sigma(\Ad(q)X)-\sigma(q)\,d\sigma(X)\,\sigma(q)^{-1}$ lies in $\mathcal{N}$. It vanishes if $X\in\uu_P$.
\end{lemma}

\begin{proof}
Suppose that the curve $a\mapsto q\,x_\gamma(a)\,q^{-1}$ lies in the group generated by the root groups of an open half space. Writing it in product coordinates and differentiating at $a=0$, both in $G$ and in $\sigma$, gives $d\sigma(\Ad(q)e_\gamma)=\sigma(q)E_\gamma\sigma(q)^{-1}$. With the half space $\{\pr{\cdot}{c}>0\}$ this proves the second assertion.

For the first it suffices to treat generators of $P$. For $q\in T$ the difference vanishes. Let $q=x_\beta(a)$ with $\pr{\beta}{c}\ge 0$ and let $X$ have weight $\nu$. Both $\Ad(q)X-X$ and $\sigma(q)\,d\sigma(X)\,\sigma(q)^{-1}-d\sigma(X)$ are sums of terms of weights $\nu+j\beta$ with $j\ge 1$. If $\pr{\nu}{c}\ge 0$, or if $\nu=-\beta$, all these weights are nonnegative on $c$. Then both $d\sigma(\Ad(q)X-X)$ and $\sigma(q)\,d\sigma(X)\,\sigma(q)^{-1}-d\sigma(X)$ are weakly raising and have trace zero, so they lie in $\mathcal{N}$. Otherwise $X$ is a multiple of $e_\nu$ for a root $\nu\in\Phi(\UPp)$ different from $-\beta$, and $\beta$ and $\nu$ lie in a common open half space, where the first paragraph applies (\lean{DatumLib/\allowbreak{}Equiv\allowbreak{}.lean}).
\end{proof}

\subsection{The isomorphisms}

\begin{proposition}[after Springer]\label{prop:springer}
If $p$ is good for $G$, there are $P$-equivariant isomorphisms of varieties $U_P\cong(\g/\pp)^*$ and $U_P\cong\uu_P$.
\end{proposition}

Compare~\cite[Proposition~3.5]{Sp}, \cite[Proposition~5.1.9 and Corollary~5.1.11]{BK}.

\begin{proof}
Take $\sigma$ from Proposition~\ref{prop:rep}. For $u\in U_P$ the linear form $X\mapsto\tr(\sigma(u)\,d\sigma(X))$ on $\g$ vanishes on $\pp$, which defines a map $\Psi\colon U_P\to(\g/\pp)^*$. Likewise $Y\mapsto(X\mapsto\tr(d\sigma(Y)\,d\sigma(X)))$ defines a linear map $d\Psi\colon\uu_P\to(\g/\pp)^*$. By Lemma~\ref{lem:compat} both maps are $P$-equivariant, since $\sigma(u)$ and $d\sigma(Y)$ pair to zero with every element of $\mathcal{N}$.

The classes of the $e_{-\beta}$ for $\beta\in\Phi(U_P)$ form a basis of $\g/\pp$. In the dual basis, $d\Psi$ sends $e_\beta$ to $\tr(E_\beta E_{-\beta})$ times the coordinate vector at $\beta$, so $d\Psi$ is an isomorphism. In product coordinates on $U_P$ and these coordinates on $(\g/\pp)^*$, the map $\Psi$ is polynomial and $T$-equivariant, both spaces having the weights $\beta\in\Phi(U_P)$, on which $c$ is positive. Its differential at the origin is $d\Psi$. By Lemma~\ref{lem:graded}, $\Psi$ is an isomorphism. The composite $d\Psi^{-1}\circ\Psi$ is the second isomorphism (\lean{DatumLib/\allowbreak{}Springer\allowbreak{}.lean}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
A $P$-equivariant isomorphism of $P$-varieties $W_0\cong W_1$ identifies the sections of $\Lb(\chi)$ on $G\times^P W_0$ and on $G\times^P W_1$ over every chart, compatibly with restriction. Hence vanishing of higher cohomology passes from one to the other (\lean{CechLib/\allowbreak{}Transport\allowbreak{}.lean}). Apply this to part~(a) and the isomorphisms of Proposition~\ref{prop:springer} (\lean{TraceLib/\allowbreak{}Assemble\allowbreak{}.lean}).
\end{proof}

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

\subsection{Code and verification}
The Lean formalization is available at the commit cited in~\cite{Repo}. It uses Lean v4.36.0, Mathlib~\cite{Mathlib} at commit \texttt{fc4f59e5\allowbreak{}77feb1a4\allowbreak{}956671bc\allowbreak{}04ac18aa\allowbreak{}af8cd842} and the Tau Ceti library~\cite{TauCeti} at commit \texttt{d91980bd\allowbreak{}c255e6e5\allowbreak{}0506be14\allowbreak{}7ad9bcb8\allowbreak{}8eb9fcc0}, both fetched as dependencies. The file \lean{Challenge\allowbreak{}.lean} contains the definitions behind Theorem~\ref{thm:main} and its statement, and imports only Mathlib. The proof is in \lean{Solution\allowbreak{}.lean} and in the 153 modules under the directory \lean{SpringerVanishing}. Together with \lean{Challenge\allowbreak{}.lean} these files have 53{,}680 lines, headers included. The development is too large to accompany this paper. The ancillary file \lean{anc/\allowbreak{}lean/\allowbreak{}Challenge\allowbreak{}.lean} is a copy of the definitions and the statement, and the full proof is at the cited commit.

The script \lean{scripts/\allowbreak{}verify\allowbreak{}.sh} of the repository confirms that all dependencies are at their pinned commits and runs \texttt{lake comparator}. This tool checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Quot\allowbreak{}.sound} and \lean{Classical\allowbreak{}.choice}. In the default mode of the script, which was run on 2 January 2027, the proof is replayed through Lean's kernel and through the independent kernel \lean{con-ron}.

The module \lean{Sanity} contains checks on the meaning of the definitions. On $\SL_2$ with the lower triangular Borel subgroup it shows that the root of $B$ is negative, that the definition of coroots recognizes the coroot of $\SL_2$, and that the dominant weight $1$ gives the globally generated bundle $\mathcal{O}(1)$. It shows, for a fiber with underlying set $k$, that Definition~\ref{def:section} agrees with the rule of~\cite[\S1.7]{KLT}. It shows that the action on $(\g/\pp)^*$ is the coadjoint action $(q\cdot\xi)(Y)=\xi(\Ad(q^{-1})Y)$, that the \v{C}ech differential has the expected signs for two charts, that a cover by one chart has no higher cohomology and that the empty cover is excluded. It also records that $P=B$, $P=G$ and $\lambda=0$ are admitted. This module is built with the project and lies outside the comparison.

\subsection{Table of correspondences}
Table~\ref{tab:lean} lists, for each numbered statement, the Lean declarations that express or prove it. Files are given relative to \lean{SpringerVanishing}, except \lean{Challenge} and \lean{Solution}. Declarations in \lean{Challenge} and \lean{Solution} lie in the namespace \lean{SpringerVanishing}. All others lie in \lean{SpringerProof}, in a subnamespace named after the folder of their file, or in \lean{SpringerProof\allowbreak{}.Shared} for \lean{Main}. These prefixes are omitted. The ancillary file \lean{anc/\allowbreak{}correspondence\allowbreak{}.csv} gives full names and line numbers. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, and \emph{composition} that the fact follows from the listed declarations by elementary steps.

{\footnotesize
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Files \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Files \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:main} & \lean{higherVanishing\_\allowbreak{}parabolic\_\allowbreak{}springer}, \lean{vanish} & \lean{Solution}, \lean{Main} \\
Theorem~\ref{thm:main}(a) & \lean{vanishC}, \lean{Setup\allowbreak{}.exactAt\_\allowbreak{}rdiag} & \lean{CechLib/\allowbreak{}Indep}, \lean{CechLib/\allowbreak{}Fiber} \\
Theorem~\ref{thm:main}(b) & \lean{transportC}, \lean{vanish\_\allowbreak{}of} & \lean{CechLib/\allowbreak{}Transport}, \lean{TraceLib/\allowbreak{}Assemble} \\
Definition~\ref{def:chart} & \lean{IsChart}, \lean{IsCover} & \lean{Challenge} \\
Definition~\ref{def:section} & \lean{IsSection} & \lean{Challenge} \\
Definition~\ref{def:cech} & \lean{CechVanishes}, \lean{HigherVanishing} & \lean{Challenge} \\
Proposition~\ref{prop:struct} & \lean{splitC}, \lean{Split}, \lean{Datum} & \lean{Main}, \lean{Shared/\allowbreak{}Interface} \\
\eqref{eq:bruhat1} & \lean{x\_\allowbreak{}neg\_\allowbreak{}root\_\allowbreak{}eq} & \lean{TraceLib/\allowbreak{}SplitBasic} \\
\eqref{eq:bruhat2} & \lean{x\_\allowbreak{}neg\_\allowbreak{}mul\_\allowbreak{}n$\alpha$} & \lean{ExtLib/\allowbreak{}Roots} \\
Lemma~\ref{lem:graded} & \lean{Chars\allowbreak{}.exists\_\allowbreak{}inv\_\allowbreak{}of\_\allowbreak{}equivariant} & \lean{RootCalc/\allowbreak{}EquivIso} \\
Lemma~\ref{lem:ext} & \lean{eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}cell}, \lean{IsExt\allowbreak{}.ext'}, \lean{IsExt\allowbreak{}.along}, \lean{IsExt\allowbreak{}.dom}, \lean{IsExt\allowbreak{}.right} & \lean{ExtLib/\allowbreak{}Extremal} \\
Lemma~\ref{lem:minors} & \lean{WB\allowbreak{}.isExt\_\allowbreak{}minor}, \lean{WB\allowbreak{}.minor\_\allowbreak{}one}, \lean{WB\allowbreak{}.num\_\allowbreak{}cell}, \lean{WB\allowbreak{}.num\_\allowbreak{}mem}, \lean{WB\allowbreak{}.exists\_\allowbreak{}proj\_\allowbreak{}cell}, \lean{WB\allowbreak{}.cellW\_\allowbreak{}pos}, \lean{WB\allowbreak{}.cellW\_\allowbreak{}zero} & \lean{ExtLib/\allowbreak{}Minors}, \lean{ExtLib/\allowbreak{}Proj} \\
Proposition~\ref{prop:hw} & \lean{hasExt}, \lean{uniq\_\allowbreak{}of\_\allowbreak{}ext}, \lean{IsExt\allowbreak{}.ext'} & \lean{ExtLib/\allowbreak{}Existence}, \lean{ExtLib/\allowbreak{}Extremal} \\
Proposition~\ref{prop:cell} & \lean{hwC}, \lean{HwData}, \lean{charC} & \lean{ExtLib/\allowbreak{}Existence}, \lean{Shared/\allowbreak{}Interface}, \lean{RootCalc/\allowbreak{}Char} \\
Definition~\ref{def:base} & \lean{Base}, \lean{Base\allowbreak{}.funs} & \lean{Shared/\allowbreak{}Interface} \\
Definition~\ref{def:Z} & \lean{Base\allowbreak{}.W}, \lean{Base\allowbreak{}.act}, \lean{Base\allowbreak{}.mom}, \lean{ZSec} & \lean{Shared/\allowbreak{}Interface} \\
Proposition~\ref{prop:inv} & \lean{deformC} & \lean{RootCalc/\allowbreak{}Deform} \\
Definition~\ref{def:trace} & \lean{ftrace} & \lean{TraceLib/\allowbreak{}Jacobian} \\
Lemma~\ref{lem:trace} & \lean{ftrace\_\allowbreak{}jac\_\allowbreak{}mul\_\allowbreak{}aeval} & \lean{TraceLib/\allowbreak{}Jacobian} \\
Proposition~\ref{prop:klt} & \lean{exists\_\allowbreak{}ctrace\_\allowbreak{}phiF}, \lean{eval\_\allowbreak{}phi0}, \lean{exists\_\allowbreak{}norm} & \lean{TraceLib/\allowbreak{}TraceCoeff}, \lean{TraceLib/\allowbreak{}TraceMain} \\
Lemma~\ref{lem:jac} & \lean{rjac\_\allowbreak{}trn} & \lean{TraceLib/\allowbreak{}TraceJac} \\
Proposition~\ref{prop:psi} & \lean{traceC}, \lean{TwSplit} & \lean{TraceLib/\allowbreak{}TraceMain}, \lean{Shared/\allowbreak{}Interface} \\
Lemma~\ref{lem:acyc} & \lean{Setup\allowbreak{}.exists\_\allowbreak{}pow\_\allowbreak{}t\_\allowbreak{}bd} & \lean{CechLib/\allowbreak{}Acyc} \\
Lemma~\ref{lem:cellfin} & \lean{Setup\allowbreak{}.nonempty\_\allowbreak{}gens}, \lean{Setup\allowbreak{}.Gens} & \lean{CechLib/\allowbreak{}TwistModule} \\
Lemma~\ref{lem:serre} & \lean{GSys\allowbreak{}.finite\_\allowbreak{}H} & \lean{CechLib/\allowbreak{}Serre} \\
Proposition~\ref{prop:uniform} & \lean{Setup\allowbreak{}.exists\_\allowbreak{}uniform\_\allowbreak{}t} & \lean{CechLib/\allowbreak{}Uniform} \\
Proposition~\ref{prop:vanishZ} & \lean{Setup\allowbreak{}.exactAt\_\allowbreak{}diag} & \lean{CechLib/\allowbreak{}Frob} \\
Lemma~\ref{lem:cover} & \lean{higherVanishing\_\allowbreak{}of\_\allowbreak{}cover}, \lean{cechVanishes\_\allowbreak{}iff} & \lean{CechLib/\allowbreak{}Indep}, \lean{CechLib/\allowbreak{}Sections} \\
Lemma~\ref{lem:good} & \lean{isGoodPrime\_\allowbreak{}iff\_\allowbreak{}forall\_\allowbreak{}lt}, \lean{isGoodPrime\_\allowbreak{}iff\_\allowbreak{}forall\_\allowbreak{}isComponent}, \lean{maxMark}, \lean{isGoodPrime\_\allowbreak{}iff} & \lean{DatumLib/\allowbreak{}GoodPrimes}, \lean{DatumLib/\allowbreak{}DatumBridge} \\
Lemma~\ref{lem:pair} & \lean{GRep\allowbreak{}.trace\_\allowbreak{}E\_\allowbreak{}mul\_\allowbreak{}E}, \lean{GRep\allowbreak{}.trace\_\allowbreak{}E\_\allowbreak{}mul\_\allowbreak{}E\_\allowbreak{}of\_\allowbreak{}ne}, \lean{GRep\allowbreak{}.idx} & \lean{DatumLib/\allowbreak{}TracePair} \\
Lemma~\ref{lem:orbs} & \lean{exists\_\allowbreak{}orbs}, \lean{OrbWt} & \lean{DatumLib/\allowbreak{}OrbitWeights} \\
Proposition~\ref{prop:rep} & \lean{exists\_\allowbreak{}springerRep} & \lean{DatumLib/\allowbreak{}OrbRep} \\
Lemma~\ref{lem:compat} & \lean{GRep\allowbreak{}.compat}, \lean{GRep\allowbreak{}.D\_\allowbreak{}ad\_\allowbreak{}of\_\allowbreak{}U} & \lean{DatumLib/\allowbreak{}Equiv} \\
Proposition~\ref{prop:springer} & \lean{springerC}, \lean{GRep\allowbreak{}.piso\_\allowbreak{}cot}, \lean{GRep\allowbreak{}.piso\_\allowbreak{}lie} & \lean{DatumLib/\allowbreak{}Springer} \\
\end{longtable}
}

\subsection{Numbering in the sources}
Where the bibliography gives an arXiv version, numbering refers to that version, except that for~\cite{KLT,BNPP} numbering and pages refer to the published versions. For~\cite{Th} the numbering is that of the Aarhus preprint. The remark of Tange on~\cite{MvdK2} is cited from the version on his homepage, which is linked in the bibliography.

\subsection{Differences between the text and the formal statements}

\emph{Functions on subsets.} In Lean, a function on a subset of $\GL_n(k)$ is represented by a function on all of $\GL_n(k)$. Regular functions are generated by the matrix entries of $g$ and of $g^{-1}$. Equalities between such functions, and the uniqueness statements in Propositions~\ref{prop:hw} and~\ref{prop:cell}(c), are required only on the subset in question.

\emph{Groups and roots.} A group is connected when it is irreducible in the Zariski topology (\lean{IsZIrred}): it is nonempty and, whenever a product of two regular functions vanishes on it, one of the factors does. Solvability is solvability as an abstract group. The Lie algebra consists of the matrices along which every polynomial in the entries that vanishes on the group has zero derivative at $1$. The torus is given by an injective homomorphism from $(k^\times)^r$ with closed image that is regular in both directions. The predicate \lean{IsCoroot} does not assert uniqueness of the coroot, and \lean{IsDomChar} imposes its conditions on every coweight satisfying it. Likewise \lean{IsGoodPrime} quantifies over every expression of a highest root as a sum of simple roots and over its nonzero coefficients. A character of $P$ extending $\lambda$ is a regular multiplicative function on $P$ with value $1$ at $1$.

\emph{Bundles and cohomology.} A $P$-variety (\lean{PVariety}) is a subset of an ambient type with an algebra of functions on that type and a relation describing the graph of the action. The structure itself imposes no axioms. The functions on $\uu_P$ are the polynomial functions on the space of all matrices, generated by the linear forms, whose restrictions to $\uu_P$ are the image of $S(\uu_P^*)$. In Definition~\ref{def:chart} the retraction $\pi$ is called $\rho$ in \lean{IsChart}, and a cover is indexed by $\{0,\dots,m-1\}$. In Definition~\ref{def:cech} the sign of $j$ is $(-1)$ raised to the number of elements of $S$ below $j$, and cochains of degree $i$ are indexed in Lean by the number $i+1$ of charts.

\emph{Organization.} The hypotheses of Theorem~\ref{thm:main} are bundled in the structure \lean{Ctx}. The main steps are propositions whose names end in \lean{C}. A declaration proving one of them may take others as hypotheses, and all of these are discharged in \lean{Main}.

\emph{Structure theory.} Proposition~\ref{prop:struct} is the existence of a structure \lean{Split}, which extends the list of axioms \lean{Datum} of a reduced root datum. There $c$ is \lean{coch}, $U_P$ is \lean{U} and $\UPp$ is \lean{Uo}. The open half space in~(d) is defined by a cocharacter. The permutation of root groups in~(d) and the covering in~(e) are stated for elements of $G$ acting on weights by a given additive map. The isomorphism in~(d) means that the product map is surjective and that each coordinate is the restriction of a regular function on $\GL_n(k)$. The structure also describes the Lie algebra of $B$.

\emph{Graded maps.} The counterpart of Lemma~\ref{lem:graded} holds over any infinite field, for any faithful family of characters of a monoid and any additive degree function on the characters.

\emph{Extremal functions.} Membership in $H^0(\mu)$ is \lean{Split\allowbreak{}.IsInd} and extremality is \lean{IsExt}. Both impose invariance under each root group separately. The data of Propositions~\ref{prop:hw} and~\ref{prop:cell}(a),~(b) are collected in \lean{HwData}, where $F_\mu$ is \lean{hw}, and the projections in~(b) are \lean{opp} and \lean{prj}. In Lemma~\ref{lem:minors}, $\Delta$ is \lean{cellF} and its weight \lean{cellW}. The counterparts of~(b) hold for every cocharacter $d$. The counterparts of Propositions~\ref{prop:cell}(c), \ref{prop:psi} and~\ref{prop:springer} and of the results of Section~\ref{sec:vanish} on $Z$ take such data as input.

\emph{The deformation.} The fiber $W$ is \lean{Base\allowbreak{}.W}, the map $\mu$ is \lean{Base\allowbreak{}.mom}, and sections of $\Lb_m$ are described by \lean{ZSec}. The counterpart of Proposition~\ref{prop:inv} also asserts that a base exists. It phrases bijectivity through the action of $u$ on $(s,1)$ and allows the extension to be a regular function on $G\times W$ evaluated at $1\in G$.

\emph{The trace.} The trace $\Tr$ is \lean{ftrace}, defined over any perfect ring of characteristic $p$, and Lemma~\ref{lem:trace} holds over any reduced such ring. Most of the development uses \lean{ctrace}, which equals $\Tr^p$. In Proposition~\ref{prop:klt}, $\varphi$ is \lean{phiF}, the word is one fixed choice, and the coordinates $y(a)$ and $v(u)$ are \lean{ptO} and \lean{ptU}, indexed by the roots $\beta_j$. Its counterpart gives a nonzero constant equal to $\Tr^p$ of every polynomial representing the function. For rational functions the trace and the Jacobian determinant are computed pointwise from a chosen fraction. Lemma~\ref{lem:jac} is stated at each point of the domain of $\theta_g$, which is \lean{trn}. The properties in Proposition~\ref{prop:psi} form the structure \lean{TwSplit}. Its operator $\psi$ takes $f$ as an extra argument, which the construction ignores, and~(b) is required over each cell intersection.

\emph{Vanishing.} The cover of Section~\ref{sec:vanish}, together with the functions $d_j$ and the inverse of $\kappa_s$, is packaged in \lean{Setup}. This structure asks only for the identity $\sum_j d_j(g)f_j(y)=F_\delta(g^{-1}y)$, and its construction chooses the $f_j$ to be a basis. There $\chi$ is the character $q\mapsto F_\lambda(q^{-1})$, and sections are extended by $0$ outside their domain. The counterpart of Lemma~\ref{lem:acyc} also covers degree $0$. In Lemma~\ref{lem:cellfin} a global section of $\Lb(d\delta)$ is a regular function with $A(gq)=F_\delta(q)^dA(g)$, and a regular function on $g_j\UPp$ is the restriction of a regular function on $\GL_n(k)$. In Lemma~\ref{lem:serre} the graded module is a \lean{GSys}, given by the action of monomials and by submodules indexed by $\Z$ that need not form a direct sum. Finite generation means that one finite set of homogeneous elements generates all of these submodules. Localizations are direct limits, and cohomological degrees are again counted by the number of indices. Proposition~\ref{prop:vanishZ} assumes a \lean{TwSplit}. Lemma~\ref{lem:cover} assumes that $G$ is closed and $P\subset G$, and allows $\chi_0$ to be replaced by any function that agrees with it on $P$.

\emph{Good characteristic.} The counterparts of Lemmas~\ref{lem:good} and~\ref{lem:orbs} use a version of goodness for root pairings, which \lean{isGoodPrime\_\allowbreak{}iff} identifies with \lean{IsGoodPrime}. The bounds of Lemma~\ref{lem:good} are the values of \lean{maxMark}. An irreducible component is a connected component of the Dynkin diagram with a numbering of its vertices (\lean{IsComponent}). The representation $\sigma$ is the structure \lean{GRep}, in which the action is $\rho$ and the expansion of $\sigma(x_\alpha(a))$ has a uniform bound on its length. The integer of Lemma~\ref{lem:pair} is \lean{idx} and $I_O(\alpha)$ is \lean{setIdx}. Membership in a Weyl orbit means lying in every set that contains $\omega$ and is stable under reflections. Each orbit of Lemma~\ref{lem:orbs} is an \lean{OrbWt}, and \lean{OrbFor} records that it belongs to a given component. For the classical types the indices are computed for a multiset of weights attached to the model, and the bound on their prime factors passes to the underlying set. The map $d\sigma$ is \lean{D} and $\mathcal{N}$ is \lean{Null}. An isomorphism in Proposition~\ref{prop:springer} is a pair of mutually inverse maps that pull regular functions back to regular functions and respect the action in one direction (\lean{PIso}). The counterpart also shows that the actions on the three fibers are total and single valued (\lean{PTotal}), which the transport of vanishing requires.

\emph{Finite checks.} Some finite facts about root systems, mostly for the exceptional types, are verified in \lean{DatumLib} by evaluation in the Lean kernel.

\subsection{Code from other sources}
The proof builds on Mathlib~\cite{Mathlib}, the repository \lean{leanprover-\allowbreak{}community/\allowbreak{}mathlib4} at commit \texttt{fc4f59e5\allowbreak{}77feb1a4\allowbreak{}956671bc\allowbreak{}04ac18aa\allowbreak{}af8cd842}, the work of the Mathlib community distributed under the Apache License~2.0. It also builds on the Tau Ceti library~\cite{TauCeti}, the repository \lean{TauCetiProject/\allowbreak{}TauCeti} at commit \texttt{d91980bd\allowbreak{}c255e6e5\allowbreak{}0506be14\allowbreak{}7ad9bcb8\allowbreak{}8eb9fcc0}, the work of the Tau Ceti contributors distributed under the Apache License~2.0. The structure theory of algebraic groups developed here rests on the theory of coordinate Hopf algebras in the Tau Ceti library, including smoothness, connectedness, tangent spaces, weight spaces, dynamic subgroups, solvable groups, and the existence and conjugacy of Borel subgroups. The proof also uses its results on Krull dimension, on root systems and their classification, and on the normality of regular rings.

\section*{Statement on the use of AI}

The results, proofs, formalization and text of this paper were produced autonomously by AI agents. The submitter set up the multi-agent proof search in which they ran and is responsible for the submission. No human mathematical contribution is claimed. Dates are in US Eastern time.

\emph{Discovery and proof.} An agent running on Grok was exploring an unrelated problem. On the morning of 31 December 2026, a few minutes after finishing informal work on Wahl's conjecture in positive characteristic, it took up the question of this paper. Its log entry at about 7:50~a.m.\ names~\cite{KLT}, assumption~(A1) of~\cite{BNPP} and the proof of Tange in type $A$~\cite{Ta}. The entry notes that Tange's degree count fails outside type $A$ and proposes to factor a splitting through an ample twist. The agent's notebook for this work lists as sources~\cite{Ta,KLT,MvdK1}, Chapter~7 of~\cite{BNPP}, Section~7 of~\cite{LN} and~\cite{Ka}, and records the argument by deformation. At about 8:05~a.m.\ the agent completed an informal proof. That draft lists the same sources as read, together with~\cite{Pr}, the work~\cite{Gran} over $\C$ and two further preprints, arXiv:math/0506348 and arXiv:1911.09414. It cites~\cite{BK,BoK,Br94,Th,Ch,AJ,Sp,BR} only through these. The accompanying list of related papers also includes~\cite{Ha}. The record does not show which of these works were read before the idea of the proof.

\emph{Formalization.} During the night from 1 to 2 January 2027, a team of seven agents running on Grok wrote the Lean proof. It follows the plan of the informal proof and replaces its cited or geometric inputs by direct arguments: a partition of unity and Serre's finiteness theorem in place of properness and finiteness of the map from $Z$ to $G$, Jacobian determinants equal to $1$ in place of a trivial canonical bundle, and its own isomorphisms of $U_P$ with $\uu_P$ and with $(\g/\pp)^*$. The proof builds on Mathlib and the Tau Ceti library, credited in Appendix~\ref{app:lean}. On 2 January a further agent running on Grok packaged the repository: it split the proof into modules, renamed namespaces and a few declarations, removed a few unused and unproved early formulations of intermediate statements, adapted the code to Lean's module system, removed references to the informal proof from comments, assembled the sanity checks and wrote the documentation and metadata.

\emph{Literature search.} An AI agent searched the literature on 31 December 2026 with 396 queries and lookups, followed the same day by 49 further queries that included a GitHub code search. A second search, on 2 January 2027 with 363 queries and lookups, covered arXiv listings and full text; citing works in Semantic Scholar, OpenAlex, OpenCitations and Crossref; zbMATH, DataCite and HAL; Zenodo, Hexagon, aiXiv, rStation, Diderot, the Palomar registry, World Research State and other collections of AI-produced proofs; MathOverflow and Left to Solve; 263 repositories of AI-produced proofs, including unmerged branches; GitHub; the websites of authors working on the problem; and the web. Two shorter searches followed on 2 January. One, with 26 queries, checked arXiv, GitHub, recent preprints and those repositories. The latest, shortly before 6~a.m., checked arXiv, the versions of 16 related papers, GitHub, 264 repositories, rStation, recent preprints and the web. None found a proof or disproof of the statement or a new version of the source papers. The closest recent preprints concern support varieties of tilting modules, the cohomology of Frobenius kernels in characteristic two, quantum groups, or geometry over $\C$.

The search cannot exclude unpublished or private work. MathSciNet was not searched. The publication lists of Thomsen and Lauritzen at Aarhus University and the homepage of Simon Riche could not be opened, so these authors were covered through arXiv and zbMATH. Of~\cite{Br94} only the first two pages were read, and of~\cite{AJ} only parts. The works~\cite{BR,FP,GR,Ray} are known through citing work, as indicated in the text. The note~\cite{Lu} could not be opened while this paper was written. Most papers with an arXiv link were read in preprint form. In the shorter searches only the top results of broad queries were read, and author sites and citation indexes were not checked again.

\emph{Review.} Separate AI reviewers examined the informal proof on 31 December 2026, and others checked fidelity to the sources and novelty of the formal proof on 2 January 2027. Five further AI agents, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof on 2 January 2027 in its form before packaging. On the same day two more AI agents checked the citations, provenance and metadata of the repository. No human expert has reviewed this work.

\emph{Writing.} An agent running on Grok wrote this paper on 2 January 2027 from the Lean proof and its documentation, and checked its statements against the formalization.

\end{document}